\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,textwidth=6.3in,textheight=8.9in,
  hcentering,top=1.0in,headheight=14pt,headsep=16pt,footskip=27pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype,fancyhdr}
\usepackage[unicode,hidelinks,bookmarksnumbered]{hyperref}

\hypersetup{
  pdftitle={Rough Physical H1\_0 Stability Threshold and Quadratic Logarithmic Obstruction for Two-Dimensional No-Slip Plane Couette Flow},
  pdfauthor={Peiwei Wu and Qian Peng},
  pdfsubject={Two-dimensional incompressible Navier-Stokes equations, plane Couette flow, no-slip boundary conditions, rough initial data, transition threshold, quadratic obstruction},
  pdfkeywords={plane Couette flow, no-slip boundary conditions, rough H1\_0 data, enhanced dissipation, boundary layer, transition threshold, quadratic obstruction, Orr mechanism}
}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\numberwithin{equation}{section}

\newcommand{\T}{\mathbb{T}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\1}{\mathbf{1}}
\newcommand{\divg}{\operatorname{div}}
\newcommand{\curl}{\operatorname{curl}}
\newcommand{\loc}{\mathrm{loc}}
\newcommand{\invar}{\mathrm{in}}
\newcommand{\cut}{\mathrm{cut}}
\newcommand{\wall}{\mathrm{wall}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cK}{\mathcal{K}}
\newcommand{\cQ}{\mathcal{Q}}
\newcommand{\cU}{\mathcal{U}}
\newcommand{\cV}{\mathcal{V}}
\newcommand{\cY}{\mathcal{Y}}
\renewcommand{\Re}{\operatorname{Re}}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doilink}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}

\makeatletter
\renewcommand{\@maketitle}{%
  \begin{center}
    \vspace*{-1.8em}
    \parbox{0.94\linewidth}{\centering\Large\bfseries\@title\par}\par
    \vspace{0.7em}
    {\large\begin{tabular}[t]{c}\@author\end{tabular}\par}
    \vspace{0.35em}
    \@date
  \end{center}}
\makeatother

\title{Rough Physical \texorpdfstring{$H^1_0$}{H1\_0} Stability Threshold and Quadratic Logarithmic Obstruction for Two-Dimensional No-Slip Plane Couette Flow}
\author{Peiwei Wu \and Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.}}
\date{2027-01-03}

\begin{document}
\maketitle
\thispagestyle{plain}

\begin{abstract}
For the two-dimensional Navier--Stokes equations in the periodic no-slip channel $\T_L \times (-1,1)$, we prove nonlinear asymptotic stability of plane Couette flow for divergence-free perturbations $v \in H^1_0$ satisfying $\|\curl v\|_2 \le c_L\sqrt{\nu/(1+\log(1/\nu))}$. We impose no trace condition on the initial vorticity and allow arbitrary horizontal flux. For $1 \le p \le 2$, a sufficient radius in the horizontal dyadic block norm $D_p$ is $c_L\sqrt{\nu}/(1+\log(1/\nu))^{1-1/p}$. Summing the blocks with lower endpoint $K_j$ satisfying $\sqrt{\nu}\,K_j \le 1$ in $\ell^1$ suffices for the radius $c_L\sqrt{\nu}$, with the remaining blocks in $\ell^2$. We estimate two moments of the vorticity in a fractional Sobolev space in time. A finite calculation with rational numbers gives the sign needed to recover the wall layer from these moments. For suitable data of unit block norm, transport of a small interior vortex by a superposition of larger velocity fields produces a quadratic response of order $\nu^{-1/2}(1+\log(1/\nu))^{1-1/p}$ in the weighted vorticity norm, even in the channel interior. This determines the sharp scale for viscosity-uniform linear approximation of real solutions. Stability on the full $H^1_0$ ball of radius $c_L\sqrt{\nu}$ remains open. We also obtain sharp bounds for wall amplification and Orr growth.
\end{abstract}

\section{Introduction}\label{sec:intro}

Consider a perturbation of plane Couette flow in the channel $\Omega = \T_L \times I$, where $I = (-1,1)$ and $\T_L = \R/(L\Z)$. Chen, Li, Wei, and Zhang~\cite{CLWZ20} proved stability at the square root of the viscosity for velocities with two square-integrable derivatives. If we control only the first derivatives, the vorticity may have no trace at either wall. Yet the wall affects its evolution even when the initial perturbation vanishes near the boundary.

To see this, consider one horizontal mode $k \ne 0$. Write $u_k = (\phi_k', -ik\phi_k)$ and $\omega_k = (\partial_y^2 - k^2)\phi_k$. With the stream function determined by Dirichlet inversion, the no-slip condition $\phi_k(\pm 1) = \phi_k'(\pm 1) = 0$ imposes two integral constraints on $\omega_k$ in place of pointwise data at $y = \pm 1$. They are
\[
  \int_{-1}^1 h_\pm(y)\,\omega_k(y)\,dy = 0,
  \qquad h_\pm(y) = \frac{\sinh(k(1\pm y))}{\sinh(2k)}.
\]
One can choose a smooth vorticity $f$ supported away from the walls so that both moments vanish initially, but the shear $e^{-ikty}f(y)$ makes the left moment nonzero at time one. In fact $\int_{-1}^1 h_-(y) e^{-iky} f(y)\,dy \ne 0$. The viscous flow must make up this deficit. A fixed amount of $L^1$ mass accumulates in a strip of width $O(\sqrt{\nu})$ at the left wall. Cauchy--Schwarz then forces amplification of order $\nu^{-1/4}$ in unweighted $L^2$ vorticity. For $v \in H^1_0$ we must control this layer without differentiating $\curl v$. In the normal flux we can use the vanishing of the velocity to offset this concentration.

There is a second difficulty even at the center of the channel. Consider the sum of $J \asymp \log(1/\nu)$ smooth solenoidal velocity fields $a_{s_j}(x,y) = a(x/s_j, y/s_j)$ at dyadic scales $s_j = s_0 2^{-j} \ge 4\sqrt{\nu}$. Each equals $e_2$ near the origin and enters the sum with coefficient $J^{-1/p}$ for $1 \le p \le 2$. At the smallest scale we add a vortex $b_{\sqrt{\nu}}$ of diameter $\sqrt{\nu}$ centered at the origin.

The sum of the larger fields satisfies $D_p(v) \lesssim_L 1$, which controls the $L^2$ norm of its curl at $p=2$. But the vertical velocities at the origin add up to $J^{1-1/p} \asymp (1+\log(1/\nu))^{1-1/p}$. Over a short time independent of viscosity, transport of the $\sqrt{\nu}$-scale vortex produces a mixed quadratic response of $L^2$ size $\nu^{-1/2}(1+\log(1/\nu))^{1-1/p}$ in the disk $x^2+y^2 < \nu$. Real polarization gives the same order for a single datum. At $p=2$ the loss $\sqrt{1+\log(1/\nu)}$ is therefore necessary for uniform linear approximation. At $p=1$ it disappears.

These examples separate the roles of the two estimates in the stability theorem. The wall dictates the weight in the vorticity norm. The logarithm in the size of the data can already be detected where that weight is bounded below.

\subsection{Equations and main results}\label{subsec:statements}

We equip $\T_L = \R/(L\Z)$ with the normalized measure $dx/L$ and $I = (-1,1)$ with ordinary Lebesgue measure $dy$. Set $\kappa = 2\pi/L$, $k = \kappa n$ for $n \in \Z$, and write $d(y) = 1 - |y|$ for the distance to the walls $\partial I = \{\pm 1\}$. Constants denoted by $C,c > 0$ may change from line to line and depend at most on the period $L$ unless other dependence is explicitly indicated. The notation $\lesssim$ carries the same convention. Throughout, we consider viscosities $0 < \nu \le \nu_*(L) \le 1$. Time norms written without an explicit interval are taken over $[0,\infty)$.

We use the curl convention $\omega = \partial_y u^1 - \partial_x u^2$. The perturbation of the Couette shear $(y,0)$ satisfies the incompressible Navier--Stokes equations with $x$-periodic pressure,
\begin{equation}\label{eq:NS}
  u_t - \nu\Delta u + y\partial_x u + (u^2,0) + u\cdot\nabla u + \nabla p = 0,
  \qquad \divg u = 0,
  \qquad u|_{\partial I} = 0,
\end{equation}
with initial velocity $u|_{t=0} = v$. Throughout, the initial velocities in the linear and nonlinear problems, including those in suprema over data, are solenoidal and belong to $H^1_0(\Omega)$.

Averaging the divergence equation in $x$ gives $\partial_y (u^2)_0 = 0$. The no-slip condition thus forces the mean velocity to have the form $(U,0)$, where a subscript $0$ denotes the horizontal average and $U = u_0^1$. On the modes $k \ne 0$ we solve $\omega_k = (\partial_y^2 - k^2)\phi_k$ with homogeneous Dirichlet conditions on $\phi_k$. For the mean we recover $U$ from $U(y) = \int_{-1}^y \omega_0(s)\,ds$. Imposing Dirichlet conditions on a mean stream function at both walls would force $\int_{-1}^1 U(y)\,dy = 0$. The periodic pressure in~\eqref{eq:NS} allows arbitrary horizontal flux.

In any function space on $\Omega = \T_L \times I$, a zero-trace subscript denotes vanishing at both walls $y = \pm 1$, with $L$-periodicity in $x$. For $1 \le p \le 2$, define the dyadic horizontal block norm of the initial vorticity and the logarithmic factor by
\begin{equation}\label{eq:Dp}
  \begin{split}
    D_p(v) &= \|(\curl v)_0\|_2 +
    \left\|\left(\sum_{2^j \le |n| < 2^{j+1}}
      \|(\curl v)_{\kappa n}\|_2^2\right)^{1/2}\right\|_{\ell^p_{j \ge 0}}, \\
    N &= 1 + \log(1/\nu), \qquad M_p = N^{1 - 1/p}.
  \end{split}
\end{equation}
Here $\ell^p_{j \ge 0}$ acts on the sequence of dyadic block norms $d_j(v) = (\sum_{2^j \le |n| < 2^{j+1}} \|(\curl v)_{\kappa n}\|_2^2)^{1/2}$. In particular, $D_2(v)$ is equivalent within a factor $\sqrt{2}$ to the physical enstrophy norm $\|\curl v\|_2 = \|\nabla v\|_2$ for solenoidal $v \in H^1_0(\Omega)$. At $p = 1$, only the horizontal blocks carry stronger $\ell^1$ summability. No positive power of horizontal or vertical frequency enters~\eqref{eq:Dp}. We write a subscript $*$ for deletion of the horizontal mean, so $u = (U,0) + u_*$ and $\omega = U' + \omega_*$, and denote by $|\partial_x|^\alpha$ multiplication by $|k|^\alpha$ on Fourier modes.

\newpage
\begin{theorem}[Nonlinear stability in rough block spaces and physical $H^1_0$]\label{thm:nonlinear}
There exist constants $c_0, c_1, C > 0$ and $\nu_* > 0$ depending only on $L$ such that for every $0 < \nu \le \nu_*$, every $1 \le p \le 2$, and every divergence-free initial velocity $v \in H^1_0(\Omega)$ satisfying
\begin{equation}\label{eq:smallness}
  D_p(v) \le \frac{c_0\sqrt{\nu}}{M_p},
\end{equation}
there is a unique global strong solution $u$ of~\eqref{eq:NS}, continuous in $H^1_0(\Omega)$ at $t = 0$ and smooth up to both walls for all $t > 0$. Setting $r = c_1\nu^{1/3}$ and $r_0 = c_1\nu$, the solution satisfies
\begin{equation}\label{eq:main-bound}
  \begin{split}
    &\sup_{t \ge 0}\Bigl[e^{r_0 t}\|U'(t)\|_2
      + e^{r t}\bigl(\|d^{1/2}\omega_*(t)\|_2
      + \nu^{1/4}\|\omega_*(t)\|_2 + \|u_*(t)\|_2\bigr)\Bigr] \\
    &\qquad + \|e^{rt}\partial_x u_*\|_{L^2_{t,x,y}}
      + \nu^{1/4}\|e^{rt}|\partial_x|^{1/2}\omega_*\|_{L^2_{t,x,y}}
      \le C D_p(v).
  \end{split}
\end{equation}
In particular, at $p = 2$, any divergence-free $v \in H^1_0(\Omega)$ obeying
$\|\curl v\|_2 \le c_0'\sqrt{\nu/(1+\log(1/\nu))}$ relaminarizes globally, with $\|\omega(t)\|_2 \to 0$ as $t \to \infty$. A stronger estimate retaining horizontal block norms and separate interior and boundary-layer vorticity components is established in Section~\ref{sec:nonlinear}, and the solution map into those spaces admits a convergent power series around zero on~\eqref{eq:smallness}, including for complex-valued data.
\end{theorem}

The only sum that costs $M_p = (1+\log(1/\nu))^{1-1/p}$ ranges over the $O(\log(1/\nu))$ horizontal blocks whose lower endpoints satisfy $\sqrt{\nu}\,K_j \le 1$, where $K_j = \kappa 2^j$. We can instead sum just these blocks absolutely. The tail and the mean will then enter through their $L^2$ norms alone.

\begin{theorem}[Square-root radius under finite low-block summability]\label{thm:finite-blocks}
Let $d_j(v)$ be the $j$-th horizontal block norm in~\eqref{eq:Dp} and $K_j = \kappa 2^j$. Define the mixed viscosity-adapted norm
\begin{equation}\label{eq:Dnu}
  D^{[\nu]}(v) = \|(\curl v)_0\|_2
    + \sum_{\sqrt{\nu}\,K_j \le 1} d_j(v)
    + \left(\sum_{\sqrt{\nu}\,K_j > 1} d_j(v)^2\right)^{1/2}.
\end{equation}
There exists $c_2 > 0$ depending only on $L$ such that for every $0 < \nu \le \nu_*$ and every divergence-free $v \in H^1_0(\Omega)$ satisfying $D^{[\nu]}(v) \le c_2\sqrt{\nu}$, all conclusions of Theorem~\ref{thm:nonlinear} hold, with the sharper right-hand side $C D_2(v)$ in~\eqref{eq:main-bound}.
\end{theorem}

Here the block estimates and analytic expansion use the mixed norm~\eqref{eq:Dnu}. The physical $L^2$ norm suffices on the tail $\sqrt{\nu}\,K_j > 1$. For example, take an arbitrary high-frequency $H^1_0$ tail and occupy a fixed number of low blocks. Cauchy--Schwarz gives the radius $c\sqrt{\nu}$ in $D_2(v)$, with the constant allowed to depend on that number.

The mean $U_{\invar} = (v^1)_0$ need not satisfy $\int_{-1}^1 U_{\invar}\,dy = 0$ or have any extra smoothness or cancellation. Its contribution to the smallness condition is $\|U_{\invar}'\|_2 \le c_2\sqrt{\nu}$ in~\eqref{eq:Dnu} and $\|U_{\invar}'\|_2 \le c_0\sqrt{\nu}/M_p$ in~\eqref{eq:smallness}.

The linear estimates underlying both results take a simpler form. With the nonlinear term omitted from~\eqref{eq:NS}, the physical $L^2$ norm of the initial curl suffices at every frequency.

\begin{theorem}[Linear enhanced dissipation in physical $L^2$ curl]\label{thm:linear}
Let $S_\nu(t)v$ denote the solution of the linearized problem obtained by dropping $u\cdot\nabla u$ in~\eqref{eq:NS}. Then~\eqref{eq:main-bound} holds with $C D_2(v)$ on the right-hand side and with no smallness assumption on $v \in H^1_0(\Omega)$. Moreover, on each nonzero mode $k \ne 0$, the exponential decay rate $r$ may be taken as $c(\nu k^2)^{1/3}$ when $0 < \sqrt{\nu}\,|k| \le 1$, and as $c\nu k^2$ when $\sqrt{\nu}\,|k| \ge 1$.
\end{theorem}

To test the factor $M_p$, write $Q_\nu(v,w)$ for the symmetric coefficient in $u(av) = a S_\nu v + a^2 Q_\nu(v,v) + O(a^3)$ for small $a$. Let $Y(u)$ denote the left side of~\eqref{eq:main-bound}. With $x$ in $[-L/2,L/2)$ we set
\begin{equation}\label{eq:Yobs}
  \cY(u) = \sup_{0 < t < 1} \|d^{1/2}\curl u(t)\|_{L^2(\Omega)},
  \qquad
  \cY_{\loc}(u) = \sup_{0 < t < 1} \|d^{1/2}\curl u(t)\|_{L^2(\{x^2+y^2 < \nu\})}.
\end{equation}

\begin{theorem}[Sharp two-sided quadratic operator norm]\label{thm:sharpness}
There exist constants $c, C, C' > 0$ and $\nu_0 > 0$ depending only on $L$ such that for all $0 < \nu \le \nu_0$ and all $1 \le p \le 2$,
\begin{equation}\label{eq:quad-sharp}
  \begin{split}
    \frac{c\,M_p}{\sqrt{\nu}}
    &\le \sup_{\substack{v\ \mathrm{real,\ smooth,\ solenoidal}\\
                      v|_{\partial I} = 0,\ D_p(v) \le 1}}
          \cY_{\loc}\bigl(Q_\nu(v,v)\bigr) \\
    &\le \sup_{D_p(v) \le 1} \cY\bigl(Q_\nu(v,v)\bigr)
     \le C \sup_{D_p(v) \le 1} Y\bigl(Q_\nu(v,v)\bigr)
     \le \frac{C' M_p}{\sqrt{\nu}}.
  \end{split}
\end{equation}
In particular, the lower bound is attained by real smooth clamped initial velocities supported strictly away from the walls, and the quadratic response is detected in the interior disk $x^2 + y^2 < \nu$ where the wall weight $d^{1/2}$ is bounded below by $1/\sqrt{2}$.
\end{theorem}

For real solutions $\cU_\nu(av)$, one direction suffices for a whole interval of amplitudes. Let $r_{\nu,p} = \sqrt{\nu}/M_p$.

\begin{theorem}[Real-data obstruction to viscosity-uniform linear approximation]\label{thm:real-obstruction}
There exist constants $c, c_*, C > 0$ and $\nu_0 > 0$ depending only on $L$ such that for all $p \in [1,2]$ and all $0 < \nu \le \nu_0$, there is a single real smooth solenoidal clamped datum $v_\nu$ with $D_p(v_\nu) \le 1$ satisfying simultaneously for all real amplitudes $0 < |a| \le c_* r_{\nu,p}$,
\begin{equation}\label{eq:real-obs}
  \frac{c\,|a|^2}{r_{\nu,p}}
  \le \cY_{\loc}\bigl(\cU_\nu(a v_\nu) - a S_\nu v_\nu\bigr)
  \le \sup_{D_p(v) \le 1} Y\bigl(\cU_\nu(av) - a S_\nu v\bigr)
  \le \frac{C\,|a|^2}{r_{\nu,p}}.
\end{equation}
Consequently, for fixed $p \in [1,2]$, a positive family of radii $R_\nu$ admits a viscosity-independent modulus of linear approximation---meaning some $s_0' > 0$ and $\beta(s) \to 0$ as $s \downarrow 0$ such that
\[
  \sup_{D_p(v) \le 1} \cY\bigl(\cU_\nu(av) - a S_\nu v\bigr) \le |a|\,\beta(s)
  \qquad (0 < |a| \le s R_\nu,\quad 0 < s \le s_0')
\]
for all sufficiently small $\nu$---if and only if $R_\nu = O_L(r_{\nu,p})$.
\end{theorem}

Smooth data already show the need for the wall weight $\nu^{1/4}$ and velocity growth up to the enhanced-dissipation time $\mu^{-1} = (\nu k^2)^{-1/3}$.

\begin{theorem}[Sharp wall amplification at a no-slip boundary]\label{thm:wall}
Fix a positive horizontal frequency $k \in \kappa\Z_{>0}$. For every $0 \le \alpha \le 1/2$, the homogeneous linear solution satisfies
\begin{equation}\label{eq:wall-upper}
  \sup_{t \ge 0} e^{c(\nu k^2)^{1/3} t}\|d^\alpha \omega_k(t)\|_2
  \le C_k \nu^{\alpha/2 - 1/4}\|\omega_k(0)\|_2.
\end{equation}
Conversely, there exists a single fixed smooth compatible initial mode with compactly supported initial curl and a fixed positive time interval $[t_1,t_2] \subset (0,2)$ on which, for every sufficiently small $\nu > 0$,
\[
  \|d^\alpha \omega_k(t)\|_{L^2(\{c_k\sqrt{\nu} \le y+1 \le C_k\sqrt{\nu}\})}
  \ge c_k' \nu^{\alpha/2 - 1/4}\|\omega_k(0)\|_2 \qquad (t \in [t_1,t_2]).
\]
In particular, the weight $\nu^{1/4}$ in both the supremum and fixed-mode spacetime terms of~\eqref{eq:main-bound} is optimal.
\end{theorem}

\begin{theorem}[Sharp linear Orr velocity growth and enhanced-dissipation timescale]\label{thm:orr}
For every nonzero mode $k$ with $0 < \eta = \sqrt{\nu}\,|k| \le 1$ and compatible $H^1_0$ data on that mode, setting $\mu = (\nu k^2)^{1/3}$, the linear velocity satisfies
\begin{equation}\label{eq:orr-upper}
  \|(S_\nu(t)v)_k\|_2
  \le C_L\bigl(1 + \min(t,\mu^{-1})\bigr) e^{-c\mu t}\|v_k\|_2 \qquad (t \ge 0),
\end{equation}
whereas for $\eta \ge 1$ one has $\|(S_\nu(t)v)_k\|_2 \le e^{-\eta^2 t/2}\|v_k\|_2$. Conversely, for each fixed $k > 0$, all sufficiently small $\nu$, and every large $T \le \mu^{-1}$, there exist smooth clamped data with $\|\omega_k(0)\|_2 \asymp_k 1$, $\|v_k(0)\|_2 \asymp_k T^{-1}$, and $\|(S_\nu(T)v)_k\|_2 \ge c_k > 0$. Setting $T = \mu^{-1}$ also precludes any viscosity-independent prefactor estimate $\|(S_\nu(t)v)_k\|_2 \le C e^{-\lambda_\nu t}\|\omega_k(0)\|_2$ with $\lambda_\nu/\mu \to \infty$.
\end{theorem}

\subsection{Comparison with earlier results}\label{subsec:prior-art}

In the periodic no-slip channel $\T_L \times (-1,1)$, Chen, Li, Wei, and Zhang~\cite[Theorem~1.1]{CLWZ20} proved nonlinear asymptotic stability for divergence-free perturbations $u_0 \in H^1_0 \cap H^2$ satisfying $\|u_0\|_{H^2} \le c\sqrt{\nu}$. Their proof combines a wall weight on each mode with a decomposition into a free evolution and a boundary correction. The preliminary linear estimate contains $k^{-2}\|\partial_y\omega(0)\|_2^2$. This term requires the second velocity derivative available for $H^2$ data. To work with compatible $L^2$ vorticity, or equivalently $H^1_0$ velocity, we estimate the time regularity of the two missing moments by a fractional Hardy inequality and Schur's test. The sign needed to invert the moment map follows from a rational calculation in Lemma~\ref{lem:transmission}.

Bedrossian and He~\cite[Theorem~1.10]{BH20} treated the linear no-slip problem for compatible $L^2$ vorticity reaching the walls. They split off the free evolution and obtained weighted estimates with logarithmic losses. For the nonlinear problem we need spacetime bounds for the forced equation as well. Almost orthogonality of the wall profiles allows us to sum the temporal frequencies without a logarithmic loss. The loss in~\eqref{eq:smallness} occurs later, when we sum horizontal frequencies in the product.

More general background shears have also been considered. For close-to-Couette flows, Bedrossian, He, Iyer, Li, and Wang~\cite{BHILW25} allow a perturbation of the background shear small in $H^4$ independently of viscosity, with $H^2$ vorticity fluctuations of size $\sqrt{\nu}|\log\nu|^{-2}$. Li, Shen, and Zhang~\cite[Theorem~1.1]{LSZ26} obtain nonlinear stability of monotone shears in a finite no-slip channel at the $H^2$-velocity radius $\|u_0\|_{H^2} \le c\sqrt{\nu}$. These results allow a wider class of shears under higher regularity assumptions on the fluctuations, namely $H^2$ velocity or $H^2$ vorticity. Here the shear is exactly Couette and the velocity regularity is $H^1_0$.

Changing the geometry or the boundary condition alters the low modes or the wall equation. Chen, Li, and Miao~\cite{CLM26} proved a $\nu^{1/2}$ threshold on the infinite no-slip channel $\R \times (-1,1)$, where nonzero horizontal frequencies can approach zero. Wei and Zhang~\cite{WZ26} proved a $\nu^{1/3}$ threshold in a finite channel with Navier slip for $H^4$ velocities.

On $\T \times \R$, Bedrossian, Masmoudi, and Vicol~\cite{BMV15} proved enhanced dissipation and an inviscid limit for Gevrey data plus a viscosity-dependent small $L^2$ remainder. Of particular relevance here is the distinction made by Masmoudi and Zhao~\cite{MZ20} between the critical logarithmic space $H^{\log}_x L^2_y$ at radius $c\sqrt{\nu}$ and $L^2$ vorticity with velocity control at radius $c\sqrt{\nu}/|\log\nu|$ \cite[Corollary~1.2]{MZ20}. In higher Sobolev spaces on $\T \times \R$ they obtained a $\nu^{1/3}$ threshold~\cite{MZ22}.

The instability results on $\T \times \R$ concern a different question. Li, Masmoudi, and Zhao~\cite{LMZ24,LMZ25} studied optimality of the $\nu^{1/2}$ threshold at critical regularity $H^1_x L^2_y$ and the dependence of stability on Gevrey regularity. For $H^s$ vorticity with $s > 0$ on $\T \times \R$, Zhao~\cite{Zha27} proved stability under $\|\omega_{\invar}\|_{H^s} \le c_s \nu^{\max\{1/3,\, 1/2 - s/5\}}$ and studied instability at low regularity. The condition $s > 0$ excludes the endpoint $s = 0$, and the geometry has no walls.

In the no-slip channel, Bian, Grenier, Masmoudi, and Zhao~\cite{BGMZ25} studied boundary-driven instability at amplitudes $\nu^\beta$ with $\beta < 1/2$, asymptotically larger than the square root of the viscosity. Their argument allows arbitrarily small forcing and assumes a Rayleigh spectral claim for which they give numerical evidence. Our interior construction uses no forcing or spectral hypothesis.

The distinction is already present at $p=2$. We show that $\sqrt{\nu/(1+\log(1/\nu))}$ is the exact scale for uniform linear approximation in $\cY$. An error comparable to the size of the initial perturbation is compatible with eventual decay. Nonlinear relaminarization on the unrestricted $H^1_0$ ball of radius $c_L\sqrt{\nu}$ thus remains open.

\subsection{How the estimates fit together}\label{subsec:org}

After rescaling a horizontal mode, we solve two complementary problems. First we prescribe the two wall moments and estimate the resulting vorticity. The half-line problem approximates the diagonal entries of the moment matrix, and decay across the channel controls its off-diagonal entries. We then ask how much regularity in time the free and forced evolutions supply to these moments. For rough initial data the decisive cancellation is at time zero. Compatibility removes a jump that would prevent the required fractional estimate.

This argument treats the lower frequencies. For $\sqrt{\nu}\,|k| \ge 1$, a direct velocity estimate suffices once the pressure is controlled uniformly in the rescaled channel. The two estimates meet in the product bound of Section~\ref{sec:nonlinear}. There we keep the wall part separate until it can be paired with a vanishing normal velocity. Section~\ref{sec:regularity} identifies the resulting solution in the strong class.

The lower bounds use different initial data. In Section~\ref{sec:obstruction} the smaller vortex tests the sum of the velocities of the larger ones. In Sections~\ref{sec:wall-sharp} and~\ref{sec:orr-sharp} one horizontal mode suffices, with its initial phase chosen according to the time of observation.

\section{No-slip moments and rescaling}\label{sec:prelim}

Dirichlet inversion recovers a velocity with zero normal component from any vorticity mode. The tangential boundary values of that velocity will give the two moments used throughout the proof. We record the norm conventions first, since the channel length will change with the mode.

We use weak derivatives and Hilbert pairings linear in the first argument. Primes denote spatial derivatives unless the argument is time. For $a,b \ge 0$, $1 < p < \infty$ and $1/p + 1/q = 1$, maximizing $ab - a^p/p$ over $a$ gives $ab \le a^p/p + b^q/q$. Homogeneity yields H\"older's inequality and Cauchy--Schwarz ($p = 2$). Completing the square gives $ab \le \delta b^2 + a^2/(4\delta)$ for $\delta > 0$. These inequalities and the $L^2$ estimates below apply to complex functions.

On $\T_L$ we use the orthonormal exponentials $e^{ikx}$ ($k = \kappa n$) for $dx/L$. On $\R$ our transform is $\widehat{f}(\xi) = \int_{\R} e^{-it\xi} f(t)\,dt$ with inverse measure $d\xi/(2\pi)$. For Plancherel's identity on $C^\infty_c(\R)$ one may insert $e^{-\epsilon\xi^2}$ in the inverse pairing. The Gaussian $(4\pi\epsilon)^{-1/2} e^{-x^2/(4\epsilon)}$ has unit mass, so passage to $\epsilon \downarrow 0$ and density give the identity in $L^2(\R)$. On $\T_L$ one uses the Fej\'er kernel $m^{-1}|\sum_{j=0}^{m-1} e^{ij\kappa x}|^2$. Odd reflection gives the sine basis on $I$. Summing squared components gives the Hilbert-valued versions.

In Schur's test we use a nonnegative kernel $K(x,y)$ and positive weights $a(x), b(y)$ satisfying $\int K(x,y) b(y)\,dy \le C a(x)$ and $\int K(x,y) a(x)\,dx \le C b(y)$. Cauchy--Schwarz applied with factors $\sqrt{K b}$ and $\sqrt{K/b}\,f$, followed by integration, bounds the $L^2 \to L^2$ norm by $C$.

For $f \in H^1$ on an interval of length at least $h_0 > 0$, integration of $f'$ from an averaging point on a subinterval of length $\min(1,h_0)$ gives $\|f\|_\infty \le C_{h_0}\|f\|_{H^1}$. If $f$ vanishes at one endpoint, integration of $(|f|^2)'$ gives $|f(x)|^2 \le 2\|f\|_2\|f'\|_2$. If $f$ vanishes at both ends we add the two estimates from the endpoints to $x$ to get $\|f\|_\infty^2 \le \|f\|_2\|f'\|_2$. Integration from one endpoint on $I = (-1,1)$ gives $\|f\|_2 \le 2\|f'\|_2$. The absolutely continuous representative justifies these arguments for weak derivatives.

Integrating by parts yields $\|\nabla v\|_2^2 = \|\curl v\|_2^2 + \|\divg v\|_2^2$ for $v \in H^1_0(\Omega)$, since the mixed cross terms cancel. On a horizontal mode $k > 0$, divergence freedom gives $v_k = (\phi', -ik\phi)$ with clamped boundary values $\phi = \phi' = 0$ at $y = \pm 1$. Conversely, a vorticity mode $w \in L^2(I)$ arises as $\curl v_k$ for such a clamped solenoidal velocity if and only if
\begin{equation}\label{eq:moments}
  \int_I h_\pm(y)\,w(y)\,dy = 0,
  \qquad h_\pm(y) = \frac{\sinh(k(1\pm y))}{\sinh(2k)}.
\end{equation}
Indeed, solving $(\partial_y^2 - k^2)\phi = w$ with $\phi(\pm 1) = 0$ by sine series gives $\phi \in H^2(I) \cap H^1_0(I)$. Integrating against the homogeneous solutions $h_\pm$ recovers the signed derivatives $\phi'(1)$ and $-\phi'(-1)$, respectively. For $k < 0$ one conjugates both the equation and the datum. This also treats complex fields, since no relation between the two input modes is needed. For $k = 0$ the condition $U(\pm 1) = 0$ amounts to the single constraint $\int_I w(y)\,dy = 0$ when the primitive is fixed at the lower wall.

Smooth compactly supported curls satisfying~\eqref{eq:moments} are dense in the compatible $L^2$ subspace. Given $w$, first approximate it in $L^2(I)$ by compactly supported smooth functions. The moment errors tend to zero. To cancel them it suffices to add multiples of two fixed bumps concentrated near distinct points. Their moment matrix is invertible for sufficiently narrow bumps since $h_+/h_-$ is strictly increasing. The correction therefore tends to zero as well. One bump suffices for the mean.

We measure distance in units of the inverse horizontal frequency. For $k > 0$ the new coordinate, channel length and viscosity parameters are
\begin{equation}\label{eq:rescaling}
  z = k(y+1), \quad H = 2k, \quad D(z) = \min(z, H-z), \quad
  \eta = \sqrt{\nu}\,k, \quad \mu = \eta^{2/3},
\end{equation}
and we define the modulated profiles by
\[
  \omega_k(t,y) = \sqrt{k}\,e^{ikt} W(t,z),
  \qquad
  u_k(t,y) = k^{-1/2} e^{ikt} V(t,z).
\]
Then $H \ge H_0 = 2\kappa > 0$, $V = (\psi', -i\psi)$, and $W = (\partial_z^2 - 1)\psi$. With the notation
\[
  h_l(z) = \frac{\sinh(H-z)}{\sinh H},
  \qquad
  h_r(z) = \frac{\sinh z}{\sinh H},
  \qquad z_l = z, \quad z_r = H - z,
\]
every derivative of $h_j$ is bounded in modulus by $C e^{-z_j}$ for $j \in \{l,r\}$. The compatibility condition~\eqref{eq:moments} reads $\int_0^H h_j W\,dz = 0$.

The two parts of the vorticity will satisfy~\eqref{eq:moments} only after addition. We therefore define $V = \cK W$ for arbitrary vorticity by solving $(\partial_z^2 - 1)\psi = W$ with $\psi(0) = \psi(H) = 0$ and setting $V = (\psi', -i\psi)$. Integration by parts against $\bar{\psi}$ gives the dual norm below. The Green kernel $\sinh(\min(z,s))\sinh(H-\max(z,s))/\sinh H$ for $-\psi$ and its first $z$-derivative are bounded by $C e^{-|z-s|}$. Thus
\begin{equation}\label{eq:biot-savart}
  \|\cK W\|_2 = \sup_{\chi \in H^1_0(0,H),\ \|\chi\|_{H^1} \le 1}
    \left|\int_0^H W\bar{\chi}\,dz\right|,
  \qquad
  \|\cK W\|_\infty \lesssim \min(\|W\|_1, \|W\|_2),
\end{equation}
and also $\|\cK W\|_2 \lesssim \|W\|_1$.

In scaled variables, the vorticity equation on mode $k > 0$ with flux forcing $-ik f_k^1 - \partial_y f_k^2$ becomes
\begin{equation}\label{eq:scaled-vort}
  \bigl(\partial_t + \eta^2(1 - \partial_z^2) + iz\bigr) W = -iF - G',
  \qquad (F,G) = \sqrt{k}\,e^{-ikt}(f_k^1, f_k^2),
  \qquad \int_0^H h_j W\,dz = 0.
\end{equation}
The scaling gives $\|W\|_{L^2_z} = \|\omega_k\|_{L^2_y}$ and $\|F\|_{L^2_z} = k\|f_k^1\|_{L^2_y}$. The velocity force is $(-G, F)$. Its curl is $-iF - G'$, and divergence freedom gives $\curl(izV + (V^2,0)) = izW$. Any remaining curl-free field on a nonzero mode is a gradient, with potential given by its first component divided by $i$. At $k = 0$ the projected horizontal force is $-f_0^2$.

For~\eqref{eq:NS} we subtract $\nabla((u\cdot u)/2)$ from $u\cdot\nabla u$ and use the fluxes $f^j = u^j \omega$ ($j = 1,2$). The dot product here is bilinear even for complex data. The two components left after subtraction are $(u^2\omega,-u^1\omega)$, so the forcing on the right of the velocity equation has the opposite sign.

\section{The half-line transmission integral}\label{sec:ode}

After transformation in time, a solution generated at one wall must carry a prescribed moment. Decay away from the wall gives an upper bound for that moment. To prescribe its value we also need a lower bound, since oscillations might cancel the integral. We first estimate the Dirichlet inverse, which will control the error of an approximate solution. The normalized half-line solution is needed only for $\Re b\ge-1/100$.

\begin{lemma}[Dirichlet resolvent estimates]\label{lem:dirichlet}
Let $T = -\partial_x^2 + a + i(x + s)$ with $a \ge 0$ and $s \in \R$. On any finite interval or on the half-line $(0,\infty)$ with homogeneous Dirichlet boundary conditions, the equation $Tv = g \in L^2$ admits a unique solution $v \in H^2 \cap H^1_0$ with $(x+s)v \in L^2$, obeying
\begin{equation}\label{eq:dirichlet-bounds}
  \|v\|_2 \le 5\|g\|_2, \quad
  \|v'\|_2^2 \le \|g\|_2\|v\|_2, \quad
  \|(x+s)v\|_2 \le 5\|g\|_2, \quad
  \|v\|_1 \le 13\|g\|_2.
\end{equation}
The same bounds with enlarged absolute constants hold for $a \ge -1/100$, and either sign of the imaginary term $i(x+s)$ is permitted.
\end{lemma}

\begin{proof}
On a finite interval the twice-integrated initial-value equation has a convergent Volterra series, by ordering the integration variables. The value of $v$ at the far endpoint depends affinely on the initial slope. A zero coefficient would give a nontrivial homogeneous Dirichlet solution, excluded by the real energy identity. This proves existence and uniqueness.

Write $X = x + s$, normalize $\|g\|_2 = 1$ and put $R = \|v\|_2$. The real part of $(Tv, v) = (g, v)$ gives $\|v'\|_2^2 \le R$. On expanding $\|Tv\|_2^2 = 1$, integration by parts in the cross term leaves only the contribution of $X' = 1$, so $\|Xv\|_2^2 \le 1 + 2\|v'\|_2\|v\|_2 \le 1 + 2R^{3/2}$. Integration of $(X|v|^2)'$ gives $R^2 \le 2\|Xv\|_2\|v'\|_2$. Combining the two inequalities yields $R^3 \le 4 + 8R^{3/2}$ if $R > 0$. This is impossible for $R \ge 5$, since $11 < 5^{3/2} < 12$ and $11^2 > 4 + 8\cdot 11$. Thus $R \le 5$ and $\|Xv\|_2 \le \sqrt{1 + 2\cdot 12} = 5$.

For the later error estimate we need an explicit integral bound. Cauchy--Schwarz with weight $(1 + X^2)^{1/2}$ gives $\|v\|_1 \le \sqrt{\pi}(\|v\|_2^2 + \|Xv\|_2^2)^{1/2} \le \sqrt{50\pi} < 13$, using $50 \cdot \frac{22}{7} < 169$ and $\frac{22}{7} - \pi = \int_0^1 x^4(1-x)^4/(1+x^2)\,dx > 0$.

For $(0,\infty)$ we solve on increasing intervals $(0,R_{\cut})$ and extend by zero in $H^1$. The bounds give a weakly convergent subsequence in $H^1$ and in $X$-weighted $L^2$. Testing on compact subintervals identifies $Tv = g$ and gives $v'' \in L^2$. Weak lower semicontinuity gives the estimates for $v$ and $Xv$. Testing the limiting equation against $v$ recovers the derivative estimate with the limiting norm on the right. For uniqueness we may use spatial cutoffs tending to $1$, with boundary error $O(\|v'\|_2\|v\|_2/R_{\cut})$.

For $-1/100 \le a < 0$ the Neumann series for $(T_0 + a)^{-1}$ about $a = 0$ has ratio at most $5/100$. Complex conjugation covers the other sign of $i(x+s)$.
\end{proof}
The next lemma converts the Dirichlet estimate into a bound for a solution with prescribed boundary value. We first study the unweighted integral on the imaginary axis. Positivity of its real part there will also rule out cancellation in every exponentially weighted integral in the statement.
\begin{lemma}[Half-line transmission estimate]\label{lem:transmission}
For $b = a + is \in \mathbb{C}$, let $w_b$ solve
\[
  w_b'' = (b + ix) w_b \quad \text{on } (0,\infty),
  \qquad w_b(0) = 1,
  \qquad w_b \in H^2(0,\infty),
  \quad x w_b \in L^2(0,\infty).
\]
There exist absolute constants $0 < \epsilon < 1/100$ and $c,C > 0$ such that for all $\Re b \ge -\epsilon$, with $\rho = (1 + |b|)^{1/2}$,
\begin{equation}\label{eq:transmission}
  |w_b(x)| \le C e^{-c\rho x},
  \qquad
  \left|\int_0^\infty e^{-\theta x} w_b(x)\,dx\right| \ge \frac{c}{\rho}
  \qquad (0 \le \theta \le 1).
\end{equation}
\end{lemma}

\begin{proof}
\emph{Step 1. Construction and large parameters.}
Writing $w_b(x) = e^{-x} + v(x)$ reduces existence to Lemma~\ref{lem:dirichlet} on $(0,\infty)$. Dirichlet uniqueness on every translated half-line gives $w_b(x) \ne 0$ for $x \ge 0$. Indeed, a zero would force $w_b$ to vanish to its right and hence everywhere by initial-value uniqueness. Normalization at the translated endpoint now gives
\[
  w_b(x+t) = w_b(x)\,w_{b+ix}(t).
\]
The local Neumann series for the Dirichlet inverse shows that $w_b$, its slope $w_b'(0)$ and $I(b) = \int_0^\infty w_b(x)\,dx$ are analytic in $\Re b > -1/100$. For $\Re b \ge 0$ integration by parts, justified by $w_b \in H^2$ and $x w_b \in L^2$, gives
\[
  \Re[-w_b'(0)] = \|w_b'\|_2^2 + a\|w_b\|_2^2 > 0.
\]
When $|b|$ is large in the slightly extended half-plane, let $r_b = \sqrt{b}$ be the branch with $\Re r_b > 0$, so $\Re r_b \gtrsim |r_b|$. The residual of $e^{-r_b x}$ has $L^2$ norm $O(|r_b|^{-3/2})$ by integrating $x^2 e^{-2\Re r_b x}$. Lemma~\ref{lem:dirichlet} and the ODE bound the error in $H^2(0,\infty)$ by $O(|r_b|^{-3/2})$ uniformly, since $\|(-\partial_x^2 + a)v\|_2 \lesssim \|g\|_2$ and expanding the square controls $\|v''\|_2$ for $a \ge 0$. For a small negative real part one absorbs the bounded zeroth-order term using the resolvent bound. The trace and integral estimates give $w_b'(0) = -r_b + O(|r_b|^{-3/2})$ and
\[
  \int_0^\infty e^{-\theta x} w_b(x)\,dx = \frac{1}{r_b + \theta} + O(|r_b|^{-3/2}).
\]
The large-parameter bound and compactness allow us to decrease $\epsilon > 0$ so that $\Re[-w_b'(0)] \gtrsim \rho$ throughout $\Re b \ge -\epsilon$. We integrate the logarithmic derivative $w_b'(x)/w_b(x) = w_{b+ix}'(0)$. For the first estimate in~\eqref{eq:transmission} it suffices that $\int_0^x (1 + |b + it|)^{1/2}\,dt \gtrsim x\rho$. The real part contributes $x(1+|a|)^{1/2}$. For the imaginary part, either $x \le |s|/2$ and hence $|s+t| \ge |s|/2$, or $|s+t| \ge x/4$ on at least half of $[0,x]$.

\emph{Step 2. Positivity of $\Re I(is)$ for $|s| \ge 16$.}
Set $r_b = \sqrt{is}$ with $\Re r_b > 0$ and $R = |r_b| = |s|^{1/2} \ge 4$. To reach the endpoint of the finite calculation with explicit constants, we retain one correction to the exponential and use
\[
  \widetilde{w}(x) = e^{-r_b x}\left(1 - i\left(\frac{x^2}{4 r_b} + \frac{x}{4 r_b^2}\right)\right).
\]
Applying $-\partial_x^2 + is$ to the correction produces $-ix e^{-r_b x}$, cancelling the leading residual. Using $\int_0^\infty x^n e^{-qx}\,dx = n!/q^{n+1}$ and $\Re r_b = R/\sqrt{2}$, the remaining residual has $L^2$ norm at most
\[
  R^{-9/2}\left(\frac{\sqrt{6!}}{4\cdot 2^{7/4}} + \frac{\sqrt{4!}}{4\cdot 2^{5/4}}\right)
  < 3 R^{-9/2}.
\]
The integral of the correction equals $-3i/(4 r_b^4)$, while Lemma~\ref{lem:dirichlet} bounds the $L^1$ norm of the difference $w_{is} - \widetilde{w}$ by $13 \cdot 3 R^{-9/2} = 39 R^{-9/2}$. Since $\Re(r_b^{-1}) = 2^{-1/2} R^{-1} > \frac{7}{10} R^{-1}$, we conclude for $R \ge 4$ that
\[
  R\,\Re I(is) \ge \frac{7}{10} - \frac{3}{4 R^3} - \frac{39}{R^{7/2}} > \frac{1}{3}.
\]

\emph{Step 3. The compact interval $[-16, 16]$.}
A translation lets us test $\Re I(is) > 0$ for every $s \in [-16, 16]$ with a single solution. We integrate $v'' = ixv$ backwards from $v(24) = 1$, $v'(24) = 0$ and keep track of $P(x) = v'(x)/5$ and $J(x) = \frac{1}{2} + \int_x^{24} v(t)\,dt$. We extend the solution by the $C^1$ cap $1 - 3t^2 + 2t^3$ on $x = 24 + t$ ($0 \le t \le 1$), continued by $0$ for $x > 25$. The cap has integral $1/2$ on $[24,25]$ and its residual under $-\partial_x^2 + ix$ has norm at most $6 + 25 = 31$. At points with $v(s)\ne0$ we translate the origin to $s \in [-16,16]$ and divide the capped solution by $v(s)$. The difference from the normalized half-line solution has zero boundary value, so Lemma~\ref{lem:dirichlet} gives
\[
  \left|I(is) - \frac{J(s)}{v(s)}\right| \le \frac{13 \cdot 31}{|v(s)|} = \frac{403}{|v(s)|}.
\]
It therefore suffices to verify $|v(s)| > 9 \cdot 10^6$ and $\Re(J(s)/v(s)) > 7/100$ for all $s \in [-16,16]$.

We describe the integer calculation used in \texttt{mesh\_certificate} in \texttt{verify.py}. The comparisons are all between integers, including those involving moduli.
\begin{itemize}
\item The step is $h = 1/128$ and the nodes are $x_j = 24 - jh$ for $0 \le j \le 5120$. The vector $(V, P_*, J_*)$ starts at $(1, 0, 1/2)$. We store real and imaginary parts as integers in units of $10^{-150}$.
\item At step $j$ we take $(a_0, b_0, c_0)$ equal to the stored vector, put $a_{-1} = 0$ and use, for $1 \le n \le 140$, the backward Taylor recurrences
\[
  a_n = -\frac{5h}{n}\,b_{n-1}, \qquad
  b_n = -\frac{ih}{5n}(x_j a_{n-1} - h a_{n-2}), \qquad
  c_n = \frac{h}{n}\,a_{n-1},
\]
rounding each real and imaginary part down to the grid $10^{-150}$ after evaluating the full right-hand side, and summing over $0 \le n \le 140$ to obtain the next stored vector.
\item Exact squared integer comparisons verify on all $5{,}121$ nodes that $\max(|V|, |P_*|, |J_*|) \le 10^{40}$, and on all $4{,}097$ nodes with $x_j \le 16$ that
\[
  |V| \ge 10^7, \quad
  \max(|P_*|, |J_*|) \le 2|V|, \quad
  A = \Re(J_*\overline{V}), \quad
  6A \ge |V|^2, \quad
  9 A^2 \ge |J_*|^2 |V|^2.
\]
\end{itemize}
There are two errors to control before the node comparisons can be used between nodes. Given an initial vector of maximum norm $B$, the recurrence and $|x_j| \le 24$ bound the unrounded coefficients by $B(6h)^n$ by induction. Summing the geometric tail gives at most $10^{40} \cdot 20^{-140}$. In the rounding error recurrence the sum of the multipliers is at most $5h + h^2/5 < 1/20$, and a single rounding contributes at most $2 \cdot 10^{-150}$. Thus each retained coefficient has error at most $3 \cdot 10^{-150}$, and the combined error in one step is at most $10^{-140}$.

The maximum row sum of the first-order system bounds its evolution over length $\ell$ by $e^{5\ell}$. Propagating each local error separately over at most $40$ gives a total error bounded by $5120 \cdot 3^{200} \cdot 10^{-140} < 10^{-30}$.

Inside each cell $[x_{j+1}, x_j]$ with $x_j \le 16$, the exact solution vector has maximum norm at most $e^{5h}(2 + 10^{-7})|V| \le 2.1|V|$ (since $e^{5h} \le (1-5h)^{-1}$). Integrating the first and third equations from the right endpoint and including the node error gives $|v - V| \le 0.09|V|$ and $|J - J_*| \le 0.02|V|$ across the entire cell. Hence
\[
  \Re(J\overline{v})
  \ge (1 - 3 \cdot 0.09) A - 0.02 \cdot 1.09\,|V|^2
  > 0.07 \cdot (1.09)^2 |V|^2
  \ge 0.07\,|v|^2,
\]
and $|v| \ge 0.91|V| > 9 \cdot 10^6$. This establishes $\Re I(is) > 0$ on $[-16,16]$, and hence on the entire imaginary axis.

\emph{Step 4. Extension to $\Re b \ge -\epsilon$ and exponential weights.}
On large right semicircles in $\{\Re b \ge 0\}$ the estimate $I(b) = b^{-1/2} + O(|b|^{-3/4})$ gives $\Re I(b) > 0$ since $\Re(b^{-1/2}) \ge |b|^{-1/2}/\sqrt{2}$. The minimum principle for $\Re I(b)$ on right half-disks now yields $\Re I(b) > 0$ on $\{\Re b \ge 0\}$. Here the mean value property follows by averaging the local power series on small circles.

The sign controls the modulus of every tail integral. Indeed, let $J_b(x) = \int_x^\infty w_b(t)\,dt = w_b(x) I(b+ix)$. Its logarithmic derivative satisfies $(\log|J_b(x)|)' = -\Re(1/I(b+ix)) < 0$, so $|J_b(x)|$ is strictly decreasing on $[0,\infty)$ with $J_b(0) = I(b)$. For any $\theta > 0$, integration by parts gives
\[
  \int_0^\infty e^{-\theta x} w_b(x)\,dx
  = I(b) - \theta \int_0^\infty e^{-\theta x} J_b(x)\,dx,
\]
whose second term has modulus strictly smaller than $\theta |I(b)| \int_0^\infty e^{-\theta x}\,dx = |I(b)|$. Thus the weighted transmission integral never vanishes on $\{\Re b \ge 0\} \times [0,1]$. Compactness on bounded $b$ together with the large-parameter asymptotics of Step~1 extends~\eqref{eq:transmission} to $\{\Re b \ge -\epsilon\} \times [0,1]$ after shrinking $\epsilon > 0$.
\end{proof}

\section{Recovering the wall layer from its moments}\label{sec:wall-layer}

For $0 < \eta = \sqrt{\nu}\,k \le 1$ we use one half-line solution at each wall. The two profiles see different temporal frequencies, since the shear takes different values at the endpoints. Exponential decay across the channel will compensate for the frequency shift when one wall influences the other.

Fix $0 \le r \le \epsilon\mu$, decreasing $\epsilon > 0$ as necessary. For the Laplace variable $p = \sigma + i\xi$ with $\sigma \ge -r$ we introduce the frequencies and length scales
\[
  \xi_l = \xi, \qquad \xi_r = \xi + H,
  \qquad
  \ell_j = \frac{\eta}{(\mu + \max(\sigma,0) + |\xi_j|)^{1/2}} \le \mu
  \qquad (j \in \{l,r\}).
\]
For scalar boundary-moment histories $q_j$ supported on $t \ge 0$ (extended by zero for $t < 0$), introduce the shifted fractional temporal Sobolev norms
\[
  \|q_j\|_{\alpha, j}^2
  = \int_{\R} (1 + |\xi_j|)^{2\alpha} |\widehat{e^{rt} q_j}(\xi)|^2\,\frac{d\xi}{2\pi}.
\]
We write $\|\cdot\|_{ab}$ for the mixed spacetime norm $L^a_t L^b_z$. A subscript $r$ on a spacetime field (such as $B_r, A_r, V_r, W_r$) denotes multiplication by $e^{rt}$. The right boundary endpoint is indicated by the index $j = r$ or explicitly in words.

\begin{lemma}[Finite-channel wall inverse]\label{lem:wall-inv}
For $0 < \eta \le 1$ and $\sigma \ge -r$, the homogeneous boundary-moment problem
\begin{equation}\label{eq:wall-ode}
  \bigl(p + \eta^2(1 - \partial_z^2) + iz\bigr) B = 0 \quad \text{on } (0,H),
  \qquad \int_0^H h_j B\,dz = b_j \quad (j \in \{l,r\}),
\end{equation}
has a unique solution $B$, analytic in $p$ for fixed $(b_l, b_r)$, admitting the decomposition $B = m_l P_l + m_r P_r$ with
\begin{equation}\label{eq:wall-profiles}
  |P_j(z)| \le C \ell_j^{-1} e^{-c z_j/\ell_j},
  \qquad
  |m_j| \le C\bigl(|b_j| + e^{-cH}|b_{j'}|\bigr) \qquad (j' \ne j),
\end{equation}
uniformly for all $0 < \nu \le \nu_*(L)$.
\end{lemma}

\begin{proof}
At the left wall we use $P_l(z) = \ell_l^{-1} w_{\beta_l}(z/\mu)$ with $\beta_l = (p + \eta^2)/\mu$. At the right wall we reflect and conjugate, evaluating the half-line solution at $(H-z)/\mu$ with parameter $\overline{p + \eta^2 + iH}/\mu$, then conjugating its value and dividing by $\ell_r$. The weight in Lemma~\ref{lem:transmission} has parameter $\theta=\mu$. Since $\eta^2 = \mu^3 \le \mu$, the decay length $\mu/\rho$ in that lemma is comparable to $\ell_j$. This gives the profile estimate in~\eqref{eq:wall-profiles} and the lower bound $|\int_0^\infty e^{-z_j} P_j\,dz_j| \gtrsim 1$.

The error in replacing the half-line integral by $\int_0^H h_j P_j\,dz$ is bounded by $C(e^{-cH/\ell_j} + \ell_j e^{-c' H})$. To see this at the left wall, observe that $h_l(z) - e^{-z} = -e^{-H} h_r(z)$ and $h_r(z) \le C z e^{-H+z}$. Integrating the latter bound against $P_l$ on $[0, H/2]$ and using the exponential tail on $[H/2, H]$ gives the asserted error. The same computation bounds the off-diagonal moment, and reflection treats the right wall.

As $\nu \downarrow 0$ the error tends to zero uniformly for $H \ge 2\kappa$ and $\eta \le 1$. Indeed, for large $H$ the exponential $e^{-c'H}$ is uniformly small, whereas on bounded ranges of $H$ we have $\ell_j \le \mu \to 0$ uniformly. Thus the $2 \times 2$ moment matrix is uniformly diagonally dominant and its off-diagonal entries are $O(e^{-c'H})$. This proves~\eqref{eq:wall-profiles} and linear independence of $\{P_l, P_r\}$.

The normalization of the profiles depends on length scales involving absolute values. To see analyticity in $p$ we use instead the initial-value basis with Cauchy data $(1,0)$ and $(0,1)$. The Volterra series converge locally uniformly in $p$, and the moment matrix in this basis is invertible by the preceding argument.
\end{proof}

We now invert on the line $\sigma = -r$. At high temporal frequencies the wall profiles concentrate on successively thinner strips. Their small overlap will let us sum the squared norms of the frequency bands at the endpoint exponents.

\begin{lemma}[Causal wall operator]\label{lem:wall-op}
Solve~\eqref{eq:wall-ode} on $\sigma = -r$ with $b_j(\xi) = \widehat{e^{rt} q_j}(\xi)$, invert the Fourier transform in $\xi$, and remove the exponential weight $e^{rt}$ to define $B(t,z)$. Then $B$ is causal (its values on $[0,T]$ depend only on $q_j|_{[0,T]}$). Writing $\cQ = \sum_{j \in \{l,r\}} \|q_j\|_{3/4, j}$, one has
\begin{equation}\label{eq:wall-op-vort}
  \|\sqrt{D}\,B_r\|_{\infty 2}
  + \sqrt{\eta}\bigl(\|B_r\|_{\infty 2} + \|B_r\|_{22}\bigr)
  + \|\cK B_r\|_{\infty\infty}
  + \|\cK B_r\|_{22}
  \lesssim \cQ,
\end{equation}
and
\begin{equation}\label{eq:wall-op-vel}
  \|\cK B_r\|_{\infty 2}
  \lesssim \sqrt{\eta} \sum_{j \in \{l,r\}} \|q_j\|_{1/4, j}.
\end{equation}
All $L^\infty_t L^2_z$ fields above admit continuous representatives in time.
\end{lemma}

\begin{proof}
The change from $\xi_l$ to $\xi_r$ costs at most $(1+H)^\alpha$ in the weight. The off-diagonal factor $e^{-cH}$ in~\eqref{eq:wall-profiles} absorbs this cost, so $\|(1+|\xi_j|)^\alpha m_j\|_{L^2_\xi} \lesssim \sum_i \|q_i\|_{\alpha, i}$ for $0 \le \alpha \le 1$.

On $\sigma = -r$ we have $\ell_j = \eta(\mu + |\xi_j|)^{-1/2}$. The profile bound gives $\|P_j\|_{L^1_z} + \|\sqrt{D}\,P_j\|_{L^2_z} \lesssim 1$ and $\|P_j\|_{L^2_z} \lesssim \ell_j^{-1/2}$. By Cauchy--Schwarz, $\|m_j\|_{L^1_\xi} \lesssim \cQ$. Fourier inversion for the suprema and Plancherel for the time integrals now give, in view of~\eqref{eq:biot-savart}, every term in~\eqref{eq:wall-op-vort} except $\|B_r\|_{\infty 2}$.

For $\|B_r\|_{\infty 2}$ and~\eqref{eq:wall-op-vel} we separate $|\xi_j| \le 1$ from the bands $2^n < |\xi_j| \le 2^{n+1}$ ($n \ge 0$). On $|\xi_j| \le 1$, Cauchy--Schwarz in $\xi$ gives a squared $L^2_z$ cost bounded by $C \int_{-1}^1 \ell_j^{-1}\,d\xi_j \lesssim \eta^{-1}$ for $B_r$. To estimate $\cK B_r$ we integrate $P_j$ from the opposite wall. The resulting primitive is bounded by $C e^{-c z_j/\ell_j}$. Integration by parts in the dual pairing~\eqref{eq:biot-savart} therefore gives a squared cost at most $C \int_{-1}^1 \ell_j\,d\xi_j \lesssim \eta$.

On the dyadic band $2^n < |\xi_j| \le 2^{n+1}$, set $l_n = \eta 2^{-n/2}$ and $a_n = \|m_j\|_{L^2(\text{band})}$. By Cauchy--Schwarz in $\xi$, the band inverses of $m_j P_j$ and of its primitive are bounded pointwise by
\[
  C\,2^{n/2} a_n l_n^{-1} e^{-c z_j/l_n}
  \qquad \text{and} \qquad
  C\,2^{n/2} a_n e^{-c z_j/l_n},
\]
respectively. The normalized exponentials $g_n(z_j) = l_n^{-1/2} e^{-c z_j/l_n}$ satisfy $|\langle g_n, g_m \rangle| \le C 2^{-|n-m|/4}$ by direct integration. The decay in the difference of the indices is summable. Expanding the squared $L^2_z$ norm and applying $2|ab| \le |a|^2 + |b|^2$ bounds the two sums by
\[
  C\eta^{-1/2}\left(\sum_{n \ge 0} 2^{3n/2} a_n^2\right)^{1/2}
  \qquad \text{and} \qquad
  C\eta^{1/2}\left(\sum_{n \ge 0} 2^{n/2} a_n^2\right)^{1/2},
\]
respectively. By the first estimate of this proof, these are bounded by $C\eta^{-1/2}\sum_i\|q_i\|_{3/4,i}$ and $C\eta^{1/2}\sum_i\|q_i\|_{1/4,i}$. Both inputs enter because the moment matrix couples the walls. Uniform convergence of the dyadic tails yields continuity in time.

It remains to check causality. For smooth inputs compactly supported in $(t_0,\infty)$, integration by parts $m$ times bounds the Laplace transforms by $C_m e^{-\sigma t_0}(1+|p|)^{-m}$ on $\sigma \ge -r$. By~\eqref{eq:wall-profiles} the inverse moment map grows at most polynomially in $p$ at fixed $(H,\eta)$. Pairing with a spatial test and integrating around rectangles, we can thus shift the inversion line to $\sigma \to +\infty$. This gives $B(t) = 0$ for $t < t_0$.

For general inputs supported in $[t_0,\infty)$ we first translate slightly to the right, mollify on a smaller scale and then truncate smoothly at large times. These approximations converge in the weighted fractional norms, since modulation by a fixed frequency preserves convergence. Applying the support property to the difference of two inputs agreeing on $[0,T]$ proves causality.
\end{proof}

\section{Interior evolution and traces of the moments}\label{sec:interior}

To apply the wall estimate we need three quarters of a time derivative of each moment. We write $W = A + B$. The interior part $A$ is the sum of a forced Dirichlet solution with zero initial data and the free full-line evolution of the initial curl. The wall part $B$ is supplied by Lemma~\ref{lem:wall-op} with input $q_j = -\int_0^H h_j A\,dz$. The two interior terms require different arguments. Duality places the derivative of the forcing on a resolvent test function, while compatibility of the initial curl permits differentiation of its moment in time.

\newpage
\begin{lemma}[Forced interior estimate]\label{lem:zero-init}
For $0 < \eta \le 1$, let $A$ solve~\eqref{eq:scaled-vort} with zero initial value and homogeneous Dirichlet boundary conditions $A|_{\{0,H\}} = 0$ in place of the moment constraints, and set $q_j = \int_0^H h_j A\,dz$. Then
\begin{equation}\label{eq:forced-interior}
  \begin{split}
    &\|A_r\|_{\infty 2} + \sqrt{\mu}\,\|A_r\|_{22} + \eta\|\partial_z A_r\|_{22}
      + \|\cK A_r\|_{22} + \sum_{j \in \{l,r\}} \|q_j\|_{3/4, j} \\
    &\qquad \lesssim \mu^{-1/2}\|F_r\|_{22} + \eta^{-1}\|G_r\|_{22}.
  \end{split}
\end{equation}
\end{lemma}

\begin{proof}
The scale on which diffusion balances the variation of the shear is $\mu = \eta^{2/3}$. Rescaling Lemma~\ref{lem:dirichlet} at this length gives, for the Dirichlet resolvent $R_p = (p + \eta^2(1-\partial_z^2) + iz)^{-1}_D$ on $\sigma \ge -r$, the bounds
\[
  \|R_p f\|_2 \lesssim \mu^{-1}\|f\|_2,
  \qquad
  \|(R_p f)'\|_2 \lesssim \mu^{-2}\|f\|_2,
\]
and the same bounds for the adjoint $R_p^*$. By duality, $\|R_p \partial_z g\|_2 \lesssim \mu^{-2}\|g\|_2$. Since $\mu^{3/2} = \eta$, Plancherel in time gives $\sqrt{\mu}\,\|A_r\|_{22} \lesssim \mu^{-1/2}\|F_r\|_{22} + \eta^{-1}\|G_r\|_{22}$. For smooth compactly supported forcing, causality follows by the contour-shift argument of Lemma~\ref{lem:wall-op}. Testing the weighted equation by $A_r$ on $[0,T]$ gives
\[
  \tfrac{1}{2}\|A_r(T)\|_2^2 + \eta^2\|A_r'\|_{L^2(0,T;L^2)}^2
  \le r\|A_r\|_{22}^2 + \|F_r\|_{22}\|A_r\|_{22}
    + \|G_r\|_{22}\|A_r'\|_{L^2(0,T;L^2)},
\]
and absorbing half of the last gradient term establishes the first three terms of~\eqref{eq:forced-interior}, with continuity in $L^2$ by density.

The preceding resolvent estimates alone lose a power of the length scale in $\|\cK A_r\|_{22}$. For this term and the traces $\|q_j\|_{3/4, j}$ we exploit the special test functions on the line $p = -r + i\xi$. For a moment we take $h = h_j$ with $b_* = (1 + |\xi_j|)^{-1}$. For the velocity we take $h = \chi \in H^1_0(0,H)$ ($\|\chi\|_{H^1} \le 1$) with $b_* = 1$. In both cases we claim
\begin{equation}\label{eq:dual-res}
  \|R_p^* h\|_2 \lesssim \mu^{-1/2} b_*^{3/4},
  \qquad
  \eta\|(R_p^* h)'\|_2 \lesssim b_*^{3/4}.
\end{equation}
We approximate the adjoint solution by $P = h/(\mu - iX)$, where $X = \xi + z$. For $h = \chi$ the uniform embedding $\|\chi\|_\infty \lesssim \|\chi\|_{H^1} \le 1$ and the substitution $X = \mu s$ in $\int (\mu^2 + X^2)^{-m}\,dX$ for $m = 1,2$ give $\|P\|_2 \lesssim \mu^{-1/2}$ and $\|P'\|_2 \lesssim \mu^{-3/2}$.

For $h = h_j$ we gain a factor $b_*$ in both estimates. Indeed, suppose $|\xi_j| > 2$. On $z_j < |\xi_j|/2$ the denominator is at least $|\xi_j|/2$ and $h_j, h_j'$ have bounded $L^2$ norms. On $z_j \ge |\xi_j|/2$ both functions are $O(e^{-|\xi_j|/2})$, so the preceding integral estimates supply the gain there as well.

When $h = h_j$ the approximation has a boundary value. We subtract from $P$ the homogeneous adjoint solution with the same endpoint values. The two conjugate profiles of Lemma~\ref{lem:wall-inv}, normalized to equal $1$ at their respective endpoints, have values at the opposite endpoints bounded by $O(e^{-cH/\ell_i})$. These are uniformly small. Each profile has $L^2$ norm $\lesssim \ell_i^{1/2}$ and its derivative has $L^2$ norm $\lesssim \ell_i^{-1/2}$. For the latter bound we use the logarithmic derivative identity, $|w_b'(0)| \lesssim (1+|b|)^{1/2}$ from the proof of Lemma~\ref{lem:transmission}, and $(1+|b+ix|)^{1/2} \le \rho + \sqrt{x}$.

The only nonzero boundary value of $P$ is bounded by $C/S$ with $S = \mu + |\xi_j|$. Solving for the two coefficients gains a factor $e^{-cH/\ell_j}$ at the opposite wall. The ratio of either thickness to the other is at most $(1 + H/\mu)^{1/2}$, which this exponential absorbs since $\ell_j \le \mu$. The boundary correction thus contributes at most
\[
  C\sqrt{\eta}\,S^{-5/4} \lesssim \mu^{-1/2} b_*^{3/4}
  \qquad \text{and} \qquad
  C\sqrt{\eta}\,S^{-3/4} \lesssim b_*^{3/4}
\]
to the respective norms in~\eqref{eq:dual-res}, using $S \ge \mu$ and $\sqrt{\eta} = \mu^{3/4}$ for $|\xi_j| \le 1$ and $S \ge |\xi_j|$ otherwise. No boundary correction is needed for $\chi \in H^1_0(0,H)$.

The boundary correction is homogeneous, so it leaves the residual unchanged. The distributional residual of $P$ in the adjoint equation is $(\eta^2 - r - \mu)P - \eta^2 \partial_z(P')$, whose zero-order and divergence source parts have $L^2$ norms $\lesssim \sqrt{\mu}\,b_*$ and $\lesssim \eta b_*$, respectively. For any solution $v$ of the adjoint Dirichlet equation with right-hand side $f + \partial_z g$, the resolvent bounds above together with the real energy estimate $\eta^2\|v'\|_2^2 \le r\|v\|_2^2 + \|f\|_2\|v\|_2 + \|g\|_2\|v'\|_2$ give
\[
  \sqrt{\mu}\,\|v\|_2 + \eta\|v'\|_2 \lesssim \mu^{-1/2}\|f\|_2 + \eta^{-1}\|g\|_2.
\]
Applying this estimate to the residual proves~\eqref{eq:dual-res}. We now pair the transformed forcing with $R_p^* h$. For the divergence term we integrate by parts, using the corrected zero trace. Plancherel in time and~\eqref{eq:biot-savart} give the remaining terms of~\eqref{eq:forced-interior}. Approximation in the two forcing norms finishes the proof.
\end{proof}

The initial term presents a different difficulty. Zero extension of compatible $L^2$ vorticity preserves its norm, but need not give any spatial regularity at the endpoints. We will differentiate the moment after evolution and estimate the resulting boundary flux in a negative Sobolev norm in time.

\begin{lemma}[Rough initial data and fractional moment traces]\label{lem:rough-initial}
Extend $f = W(0) \in L^2(0,H)$ by zero to $\R$, and let $A$ be the restriction to $(0,H)$ of the homogeneous full-line solution of~\eqref{eq:scaled-vort} with no boundary conditions. If $f$ satisfies the no-slip compatibility moments~\eqref{eq:moments} in scaled coordinates, then the left-hand side of~\eqref{eq:forced-interior} is bounded by $C\|f\|_2$.
\end{lemma}

\begin{proof}
In the spatial Fourier transform on $\R$ the shear becomes a translation. Integration along characteristics gives
\[
  \widehat{A}(t,\zeta) = e^{-\eta^2(t + \int_0^t (\zeta+s)^2\,ds)} \widehat{f}(\zeta + t).
\]
Completing the square in the exponent gives the physical-space representation
\begin{equation}\label{eq:kelvin-kernel}
  A(t,z) = e^{-\eta^2(t + t^3/12)} \int_{\R} g_t(z-s)\,e^{-it(z+s)/2} f(s)\,ds,
  \qquad
  g_t(x) = \frac{e^{-x^2/(4\eta^2 t)}}{\sqrt{4\pi \eta^2 t}}.
\end{equation}
Since $\eta^2 t^3 = (\mu t)^3$ and $r \le \epsilon\mu$, we have $e^{rt}\|A(t)\|_2 \le C e^{-c(\mu t)^3}\|f\|_2$. This gives the $L^\infty_t L^2_z$ and $L^2_t L^2_z$ bounds. The full-line energy identity then gives $\eta\|\partial_z A_r\|_{22} \lesssim \|f\|_2$. We extend the tests $\chi \in H^1_0(0,H)$ in~\eqref{eq:biot-savart} by zero to $\R$ and apply Plancherel in space to obtain
\[
  \|\cK A_r\|_{22}^2
  \le C \int_0^\infty \!\! \int_{\R} \frac{|\widehat{f}(\zeta+t)|^2}{1 + \zeta^2}\,d\zeta\,dt
  \lesssim \|f\|_2^2
\]
by integrating in $t$ at fixed $\zeta + t$. Indeed the integral of the Cauchy weight in $\zeta$ is uniformly bounded for every value of $\zeta + t$.

For the moments we need an estimate that allows jumps in a weight at the walls. Let $h$ be absolutely continuous on $(0,H)$ and extend it by zero. Suppose its $L^\infty$ norm, $L^2$ norm, interior variation $\int_0^H |h'|\,dz$ and two jumps are bounded by $C$. We claim
\begin{equation}\label{eq:weight-L2}
  \left\|e^{rt} \int_0^H h(z) A(t,z)\,dz\right\|_{L^2_t} \lesssim \|f\|_2.
\end{equation}
Replacing $h(z)$ by $h(s)$ in the integral obtained from~\eqref{eq:kelvin-kernel} gives $e^{rt - \eta^2(t + t^3/3)} \widehat{hf}(t)$. Plancherel bounds this term in $L^2_t$. The difference $z \mapsto h(z) - h(z-x)$ has $L^1$ norm at most $C|x|$, by integration of $|h'|$ and inclusion of both jumps. Its $L^2$ norm is thus at most $C|x|^{1/2}$. Integration against $g_t(x)$ bounds the error at each time by $C e^{-c(\mu t)^3}(\eta\sqrt{t})^{1/2}\|f\|_2$. Its squared time integral is $O(\|f\|_2^2)$ since $\eta\mu^{-3/2} = 1$.

We will apply~\eqref{eq:weight-L2} to $h_j$ and $(z - z_j^0) h_j$, with $z_l^0 = 0$ and $z_r^0 = H$. The second weight appears when we differentiate after modulation by the value of the shear at the wall.

Two applications of Schur's test control the boundary flux. The first transfers a power of time to a negative derivative. For $B$ supported on $t > 0$ we have
\begin{equation}\label{eq:hardy-frac}
  \|(1 + |\xi|)^{-1/4} \widehat{B}\|_{L^2_\xi} \lesssim \|t^{1/4} B\|_{L^2_t}.
\end{equation}
Indeed, write $|\xi|^{-1/2} = C \int_0^\infty a^{-3/4} e^{-a\xi^2}\,da$ and use Plancherel with the Gaussian kernel. The substitution $a = (t-s)^2/u$, first for smooth compactly supported $B$, bounds the squared norm with the larger weight $|\xi|^{-1/2}$ by a constant times $\iint |t-s|^{-1/2} |B(t)| |B(s)|\,dt\,ds$. Absolute values on the physical side justify the integration by truncation. In terms of $t^{1/4}|B(t)|$ the kernel is $t^{-1/4} |t-s|^{-1/2} s^{-1/4}$. Schur's test with weight $t^{-1/2}$ applies since $\int_0^\infty |1-v|^{-1/2} v^{-3/4}\,dv < \infty$. Density gives the asserted inequality, and modulation allows an arbitrary shift of the frequency weight.

The second application controls the heat trace over all diffusion lengths. For $z_0 \in \{0,H\}$ we put $a = \eta\sqrt{t}$. The Gaussian averages satisfy
\begin{equation}\label{eq:trace-schur}
  (T_a f) = \int_{\R} a^{-1} e^{-|s-z_0|^2/(8a^2)} |f(s)|\,ds,
  \qquad
  \int_0^\infty |T_a f|^2\,da \lesssim \|f\|_2^2.
\end{equation}
Schur's test with weights $|s-z_0|^{-1/2}$ and $a^{-1/2}$ applies because $\int_0^\infty e^{-v^2/8} v^{-1/2}\,dv < \infty$. From~\eqref{eq:kelvin-kernel}, absorbing $ta = (\mu t)^{3/2}$ into part of the cubic exponential gives
\[
  e^{rt}|A(t,z_0)| \lesssim e^{-c(\mu t)^3} T_a f,
  \qquad
  e^{rt}|A'(t,z_0)| \lesssim a^{-1} T_a f.
\]
Changing variables via $t = (a/\eta)^2$ produces the exact Jacobian identity $\eta^4 t^{1/2} a^{-2}\,dt = 2\eta\,da$, so
\[
  \eta^4 \int_0^\infty t^{1/2} e^{2rt}|A'(t,z_0)|^2\,dt
  \lesssim \eta \int_0^\infty |T_a f|^2\,da \lesssim \eta\|f\|_2^2 \le \|f\|_2^2.
\]
For the undifferentiated trace, $T_a f \lesssim a^{-1/2}\|f\|_2$ gives $\eta^4 \int_0^\infty t^{1/2} e^{2rt}|A(t,z_0)|^2\,dt \lesssim \eta^3\mu^{-1}\|f\|_2^2 \le \|f\|_2^2$.

We can now differentiate the moment. The identity $\widehat{e^{it z_j^0}q_j}(\xi)=\widehat q_j(\xi-z_j^0)$ explains the sign of the shift. We differentiate the zero extension of $e^{rt + it z_j^0} q_j(t)$ on $\R$. Since $f$ satisfies~\eqref{eq:moments}, $q_j(0+) = 0$. Thus extension creates no Dirac mass at $t = 0$. Integration by parts cancels the interior diffusion against the zeroth-order viscous term because the moment weight solves the homogeneous equation. After removal of the exponential factor the derivative is
\begin{equation}\label{eq:moment-deriv}
  r q_j - i\int_0^H (z - z_j^0) h_j A\,dz + \eta^2 \bigl[h_j A' - h_j' A\bigr]_0^H.
\end{equation}
The first two terms are bounded in $L^2_t$ by~\eqref{eq:weight-L2}. For the boundary terms the preceding trace bounds and~\eqref{eq:hardy-frac} give the $(1+|\xi_j|)^{-1/4}$-weighted Fourier $L^2$ estimate. Since $1 + |\xi_j|^2 (1 + |\xi_j|)^{-1/2} \asymp (1 + |\xi_j|)^{3/2}$, we obtain $\|q_j\|_{3/4, j} \lesssim \|f\|_2$. These integrations by parts hold first for smooth compactly supported compatible $f$. The moment-preserving approximation in Section~\ref{sec:prelim} gives the result for the stated data.
\end{proof}

Both interior evolutions now supply the wall operator with the required time regularity. Their sum can be corrected without changing the initial value.

\begin{proposition}[Low-frequency linear solution]\label{prop:low-modes}
For $0 < \eta \le 1$, let $A$ be the sum of the interior fields from Lemmas~\ref{lem:zero-init} and~\ref{lem:rough-initial}, and let $B$ be the causal wall inverse of Lemma~\ref{lem:wall-op} driven by $q_j = -\int_0^H h_j A\,dz$. Then $W = A + B$ is a causal solution of~\eqref{eq:scaled-vort}, continuous in $L^2(0,H)$ from $W(0)$, satisfying
\begin{equation}\label{eq:low-mode-est}
  \begin{split}
    &\|A_r\|_{\infty 2} + \sqrt{\mu}\,\|A_r\|_{22}
      + \|\sqrt{D}\,B_r\|_{\infty 2}
      + \sqrt{\eta}\bigl(\|W_r\|_{22} + \|W_r\|_{\infty 2}\bigr)
      + \|V_r\|_{22} + \|V_r\|_{\infty\infty} \\
    &\qquad \lesssim \|W(0)\|_2 + \mu^{-1/2}\|F_r\|_{22} + \eta^{-1}\|G_r\|_{22}.
  \end{split}
\end{equation}
\end{proposition}

\begin{proof}
Inverting~\eqref{eq:wall-ode} in distributions shows that $B$ solves the homogeneous equation on $(0,H)$. Continuity and support in $[0,\infty)$ give $B(0) = 0$. By construction and continuity the moments of $A + B$ vanish for every $t \ge 0$. Combining~\eqref{eq:biot-savart}, \eqref{eq:wall-op-vort}, \eqref{eq:forced-interior} and Lemma~\ref{lem:rough-initial} gives~\eqref{eq:low-mode-est} since $\eta \le \mu$. Section~\ref{sec:stokes} identifies this solution in the velocity class.
\end{proof}

\section{The Stokes estimate at high frequencies and the mean}\label{sec:stokes}

For scaled lengths $H \ge H_0 = 2\kappa$ a bound on the shear by its maximum would grow with the length of the channel. At frequencies $\eta \ge 1$ we can avoid that loss by testing the projected velocity equation with the Stokes operator. The pressure term in this test is controlled by the normal component alone.

On $(0,H)$ let $\cH$ be the closed subspace of $L^2(0,H)^2$ of velocities $V = (\psi', -i\psi)$ with $\psi \in H^1_0(0,H)$. The form space $\cV \subset \cH$ consists of the clamped velocities in $H^1_0(0,H)^2$, corresponding to $\psi \in H^2_0(0,H)$. The map $\psi \mapsto V$ is an isometry from $H^1_0$ to $\cH$. Velocities generated by $C^\infty_c(0,H)$ streams are dense in $\cH$ and $\cV$. For $\cV$ one extends the stream by zero, contracts slightly toward $H/2$ and mollifies. The vanishing of $\psi$ and $\psi'$ prevents boundary measures in $\psi''$.

Let $\Pi : L^2(0,H)^2 \to \cH$ be the orthogonal projection. The orthogonal complement of its range consists of the scaled gradients $(ip, p')$ with $p \in H^1(0,H)$, as one sees by testing against compactly supported streams.

\begin{lemma}[Uniform modal Stokes ellipticity]\label{lem:stokes}
The positive self-adjoint Stokes operator $\cA = \Pi(1 - \partial_z^2)$ with domain $\cV \cap H^2(0,H)^2$ has an orthonormal eigenbasis in $\cH$ with eigenvalues at least $1$. Uniformly for all $H \ge H_0$,
\begin{equation}\label{eq:stokes-elliptic}
  \|V\|_{H^2} \lesssim \|\cA V\|_2,
  \qquad
  (\cA V, V) = \|V\|_2^2 + \|V'\|_2^2 = \|W\|_2^2.
\end{equation}
\end{lemma}

\begin{proof}
Integration by parts gives the energy identity. To isolate the gradient removed by the projection, let $V \in \cV \cap H^2$ have curl $W \in H^1$ and write $W = W_D + W_h$. Here $W_h$ solves $(1 - \partial_z^2)W_h = 0$ with the same values as $W$ at $z \in \{0,H\}$. Differentiation gives $(1 - \partial_z^2)V = (-W', iW)$, whose Leray projection is
\[
  \cA V = (-W_D', i W_D),
\]
because $(-W_h', iW_h) = (i(iW_h'), (iW_h')')$ is a scaled gradient. The moments $\int_0^H h_j W\,dz = 0$ imply that $W_h$ is the negative of the $L^2$ projection of $W_D$ onto $\operatorname{span}\{h_l, h_r\}$.

On this span $\|g\|_{H^m} \le C_{m,H_0}\|g\|_2$ uniformly for $H \ge H_0$ and integer $m \ge 0$. Indeed, the derivatives of $h_l, h_r$ have bounded $L^2$ norms. The $2 \times 2$ Gram matrix is uniformly positive definite by continuity and linear independence on bounded ranges of $H$ and convergence to $\frac{1}{2} I_2$ as $H \to \infty$. Consequently $\|W\|_{H^1} \lesssim \|W_D\|_{H^1} = \|\cA V\|_2$. Substitution in $(1 - \partial_z^2)V = (-W', iW)$ gives~\eqref{eq:stokes-elliptic}.

Conversely, given $g = (\chi', -i\chi) \in \cH$, put $W_D = -\chi$ and subtract its projection onto $\operatorname{span}\{h_l, h_r\}$ to obtain $W$. Then $V = \cK W$ gives $\cA^{-1} g$. The energy identity and symmetry make this inverse positive and self-adjoint. At fixed $H$ it is compact, since bounded sets in $H^1_0$ have uniformly small sine-series tails. Successive variational maximization on orthogonal complements gives a complete orthonormal eigenbasis of $\cH$. By the form identity, the squared form norm is the eigenvalue-weighted sum of squared coefficients.
\end{proof}

In the next estimate the dependence on $H$ matters only in the shear term. Testing first with the velocity will supply the lower order norm needed to control this term in the second test.

\begin{proposition}[High-frequency linear solution]\label{prop:high-modes}
If $\eta \ge 1$ and $0 \le r \le \eta^2/8$, then the solution of~\eqref{eq:scaled-vort} satisfies
\begin{equation}\label{eq:high-mode-est}
  \|W_r\|_{\infty 2} + \eta\|W_r\|_{22} + \eta\|V_r\|_{22} + \|V_r\|_{\infty\infty}
  \lesssim \|W(0)\|_2 + \eta^{-1}\bigl(\|F_r\|_{22} + \|G_r\|_{22}\bigr).
\end{equation}
\end{proposition}

\begin{proof}
We work first on finite sums of Stokes eigenvectors. For $Z = e^{rt} V$ the projected equation is
\[
  Z_t + \eta^2 \cA Z - r Z + \Pi\bigl(iz Z + (Z^2, 0)\bigr) = \Pi e^{rt}(-G, F) = g,
\]
where we test only against the chosen eigenvectors. Taking the real part of the pairing with $Z$ and using $|(Z^2, Z^1)| \le \frac{1}{2}\|Z\|_2^2$ and $r \le \eta^2/8$, we obtain
\[
  \sup_{t \ge 0}\|Z(t)\|_2^2 + \eta^2 \int_0^\infty \|Z\|_{H^1}^2\,dt
  \lesssim \|Z(0)\|_2^2 + \eta^{-2}\int_0^\infty \|g\|_2^2\,dt,
\]
since $1 - \frac{1}{8} - \frac{1}{2} - \frac{1}{8} = \frac{1}{4} > 0$ absorbs the shear coupling, exponential weight, and forcing.

In the test against $\cA Z$, integration by parts gives $|\Re(iz Z, (1 - \partial_z^2)Z)| \le \|Z\|_2\|Z'\|_2$ for the unprojected term. To pass to the projected term we use the estimate for $(1 - \Pi)(z Z)$ given by
\[
  \|(1 - \Pi)(z Z)\|_2 \le \|Z^2\|_2,
\]
as follows by pairing with a unit scaled gradient $(ip, p')$. Integration by parts gives the pairing of $\divg(z Z) = Z^2$ with the scalar potential, up to sign. This potential has norm at most one. Lemma~\ref{lem:stokes} thus bounds the projection error in the test by $C\|Z\|_2\|\cA Z\|_2$. Since $\|Z\|_{H^1} \le \|\cA Z\|_2$, Young's inequality gives
\[
  \frac{d}{dt}\|Z\|_{H^1}^2 + c\eta^2\|\cA Z\|_2^2
  \le C\eta^{-2}\bigl(\|Z\|_2^2 + \|g\|_2^2\bigr).
\]
Integrating in time, invoking the preceding energy estimate, and using $\eta \ge 1$ together with~\eqref{eq:biot-savart} proves~\eqref{eq:high-mode-est}.

We justify passage to the limit and identify the solution at low frequencies as well. At fixed $H$ the lower order operator on $\cH$ is bounded. Iteration of the variation-of-constants formula in the eigenbasis of $\cA$ gives a unique solution in $C_t \cH$ on each finite time interval, since the ordered integrals have a factorial denominator. For data in $\cV$ and $g \in L^2_t \cH$ we can include the bounded terms in the right-hand side. The scalar equation $b' + \eta^2\lambda b = g_\lambda$ gives
\begin{equation}\label{eq:modal-heat}
  \lambda |b(t)|^2 + \eta^2 \int_0^t \lambda^2 |b(s)|^2\,ds
  \le \lambda |b(0)|^2 + \eta^{-2}\int_0^t |g_\lambda(s)|^2\,ds,
\end{equation}
which upon summation gives $V \in C_t \cV$ and $\cA V, V_t \in L^2_t \cH$. In particular, the tails converge in the form norm uniformly on compact time intervals. This justifies the tests above. In Proposition~\ref{prop:low-modes} the velocity $V = \cK W$ belongs to $C_t \cV$ by the curl identity. The vorticity equation gives the weak velocity equation on compactly supported smooth streams and hence on $\cV$ by density. Its coefficients thus satisfy the same variation-of-constants equations, proving uniqueness.
\end{proof}

The mean satisfies $U_t - \nu U'' = -f_0^2$ with $U(\pm 1) = 0$. For $r_0 \le \nu/8$ we test with $-e^{2r_0 t} U''$, or apply~\eqref{eq:modal-heat} in the sine basis. The weight costs $r_0\|U'\|_2^2 \le 4 r_0\|U''\|_2^2$ by integration by parts and $\|U\|_2 \le 2\|U'\|_2$. Absorption gives
\begin{equation}\label{eq:mean-est}
  \|e^{r_0 t} U'\|_{\infty 2} + \sqrt{\nu}\,\|e^{r_0 t} U''\|_{22}
  \lesssim \|U'(0)\|_2 + \nu^{-1/2}\|e^{r_0 t} f_0^2\|_{22}.
\end{equation}

\section{Products of modes and nonlinear stability}\label{sec:nonlinear}

The two components of the flux have different estimates. A small horizontal output frequency improves the bound on the tangential flux. For the normal flux we will use the vanishing of the normal velocity at the wall. We first put the low and high frequency estimates on a common time scale.

We take $c_1 > 0$ so small that $r = c_1 \nu^{1/3} \le \epsilon\mu$ for $0 < \eta_k = \sqrt{\nu}\,|k| \le 1$, $r \le 1/8$ for $\eta_k > 1$, and $r_0 = c_1\nu \le \min(r, \nu/8)$. For instance, we may take $c_1 = \min(1/8, \epsilon\kappa^{2/3})/2$. The frequency weights are
\[
  a_k = \min(\eta_k^{2/3}, 1),
  \qquad
  b_k = \max(1, \eta_k).
\]
For $k$ let $E_k$ be the left-hand side of~\eqref{eq:low-mode-est} if $0 < \eta_k \le 1$ (with conjugation for $k < 0$) and of~\eqref{eq:high-mode-est} if $\eta_k > 1$. We take $E_0$ from~\eqref{eq:mean-est}. On low modes the decomposition $\omega_k = A_k + B_k$ in physical variables is part of the unknown. On high modes we set $A_k = \omega_k$, $B_k = 0$, and for $k = 0$ we set $A_0 = U'$, $B_0 = 0$.

Given a nonnegative sequence $e = (e_k)_{k \in \kappa\Z}$, we write $\cD_p(e)$ for~\eqref{eq:Dp} with $\|(\curl v)_k\|_2$ replaced by $e_k$. Our solution norm is $X_p = \cD_p(E)$.

Combining Propositions~\ref{prop:low-modes} and~\ref{prop:high-modes} in physical variables yields, for every $k \ne 0$,
\begin{equation}\label{eq:unified-linear}
  E_k \lesssim \|(\curl v)_k\|_2
    + \nu^{-1/2}\bigl(a_k \|e^{rt} f_k^1\|_{22} + \|e^{rt} f_k^2\|_{22}\bigr),
\end{equation}
where the spatial variable is $y \in I$. Indeed, on low modes $\sqrt{\nu}\,|k|\mu^{-1/2} = \eta_k^{2/3} = a_k$. The definition of $E_k$ and~\eqref{eq:biot-savart} give
\begin{equation}\label{eq:component-bounds}
  \begin{split}
    &\|e^{rt} A_k\|_{\infty 2}
      + \sqrt{|k|}\,\|e^{rt} \sqrt{d}\,B_k\|_{\infty 2}
      + \sqrt{|k|}\,\|e^{rt} u_k\|_{\infty\infty}
      + |k| b_k \|e^{rt} u_k\|_{22} \lesssim E_k, \\
    &\|e^{rt} \omega_k\|_{22} \lesssim
      \begin{cases}
        \eta_k^{-1/2} E_k & (0 < \eta_k \le 1), \\
        \eta_k^{-1} E_k   & (\eta_k > 1),
      \end{cases} \\
    &\|e^{rt} u_k^2/\sqrt{d}\|_{2\infty} \lesssim \frac{E_k}{b_k},
      \qquad
      \|e^{rt} u_k^2\|_{2\infty} \lesssim \frac{E_k}{\sqrt{|k|}\,b_k},
      \qquad
      \|e^{rt} u_k\|_{2\infty} \lesssim \frac{\|e^{rt}\omega_k\|_{22}}{\sqrt{|k|}}.
  \end{split}
\end{equation}
For the first bound in the last line we integrate $\partial_y u_k^2 = -ik u_k^1$ from the nearer wall. The second follows from $\|u_k^2\|_\infty^2 \le 2|k|\|u_k^1\|_2\|u_k^2\|_2$ and the third from~\eqref{eq:biot-savart}. For the mean, integration from $y = -1$ gives $\|e^{r_0 t} U\|_{\infty\infty} \le \sqrt{2}\,E_0$.

We can already recover the linear theorem. Since $\ell^p$ controls $\ell^2$, the lower bound $|k| \ge \kappa$ and the estimate $\sqrt{\eta_k}\,\|W_r\|_{\infty 2} \lesssim E_k$ at low frequencies bound the left-hand side of~\eqref{eq:main-bound} by $C X_p$. Taking zero forcing gives Theorem~\ref{thm:linear}. For a single mode we may retain the decay rate in~\eqref{eq:low-mode-est} or~\eqref{eq:high-mode-est}.

\begin{lemma}[Bilinear frequency summation]\label{lem:products}
Suppose $u, \widetilde{u}$ have finite solution norms $X_p, \widetilde{X}_p$, and set $f^j = u^j \curl\widetilde{u}$ ($j = 1,2$). Define
\[
  R_k = a_k\|e^{rt} f_k^1\|_{22} + \|e^{rt} f_k^2\|_{22} \quad (k \ne 0),
  \qquad
  R_0 = \|e^{r_0 t} f_0^2\|_{22}.
\]
Then
\begin{equation}\label{eq:bilinear-Dp}
  \cD_p(R) \lesssim M_p X_p \widetilde{X}_p.
\end{equation}
\end{lemma}

\begin{proof}
For a term with $k = l + m$, let $l$ be the velocity frequency and $m$ the vorticity frequency. When $l,m \ne 0$ the two input weights dominate the output weight, including at zero output since $r_0 \le r$. We keep the splitting in the vertical flux $u_l^2 \widetilde{\omega}_m = u_l^2 \widetilde{A}_m + u_l^2 \widetilde{B}_m$. By~\eqref{eq:component-bounds},
\[
  \|e^{rt} u_l^2 \widetilde{A}_m\|_{22} \lesssim \frac{E_l \widetilde{E}_m}{\sqrt{|l|}\,b_l},
  \qquad
  \|e^{rt} u_l^2 \widetilde{B}_m\|_{22} \lesssim \frac{E_l \widetilde{E}_m}{\sqrt{|m|}\,b_l}
  \quad (\text{present only when } \eta_m \le 1),
\]
where the second estimate pairs $u_l^2/\sqrt{d}$ in $L^2_t L^\infty_y$ with $\sqrt{d}\,\widetilde{B}_m$ in $L^\infty_t L^2_y$. This is where the vanishing of the normal velocity compensates for the concentration of vorticity. The same estimates hold at $k = 0$, where only vertical products enter $R_0$.

For $a_k u_l^1 \widetilde{\omega}_m$ with $k \ne 0$ the choice of time norms depends on which frequencies lie below the viscous cutoff.
\begin{itemize}
\item \emph{Two low inputs ($\eta_l, \eta_m \le 1$).} Pairing $u_l^1$ in $L^\infty_t L^\infty_y$ with $\widetilde{\omega}_m$ in $L^2_t L^2_y$ costs $a_k/\sqrt{|l|\eta_m}$. With $h = \max(|l|,|m|)$ we have $|k| \le 2h$ and hence
\[
  \frac{a_k}{\sqrt{|l|\eta_m}}
  \le \frac{\min((2\sqrt{\nu}\,h)^{2/3}, 1)}{\sqrt{|l|\,\sqrt{\nu}\,|m|}}
  \le \frac{2^{2/3}(\sqrt{\nu}\,h)^{1/6}}{\sqrt{\min(|l|,|m|)}}
  \le \frac{2^{2/3}}{\sqrt{\min(|l|,|m|)}},
\]
regardless of the signs of the inputs and the position of the output relative to the cutoff.
\item \emph{Low $l$, high $m$ ($\eta_l \le 1 < \eta_m$).} The same pairing yields $a_k/(\sqrt{|l|}\,\eta_m) \le 1/\sqrt{|l|}$.
\item \emph{High $l$, low $m$ ($\eta_m \le 1 < \eta_l$).} The same pairing gives $a_k/\sqrt{|l|\eta_m} \le 1/\sqrt{|l|\eta_m} = (\eta_l |m|)^{-1/2} \le 1/\sqrt{|m|}$.
\item \emph{Two high inputs ($\eta_l, \eta_m > 1$).} We put $u_l^1$ in $L^2_t L^\infty_y$ and $\widetilde{\omega}_m$ in $L^\infty_t L^2_y$, which gives $a_k/(\sqrt{|l|}\,\eta_l) \le 1/(\sqrt{|l|}\,\eta_l)$. Opposite input signs can put the output below the cutoff.
\end{itemize}
Thus every term with two nonzero inputs, whether $k \ne 0$ or $k = 0$, is bounded by a constant times $w(\min(|l|,|m|)) E_l \widetilde{E}_m$, where
\begin{equation}\label{eq:conv-weight}
  w(s) = \frac{1}{\sqrt{s}\,\max(1, \sqrt{\nu}\,s)}.
\end{equation}
For $l = 0, m \ne 0$ the only term is $a_m U \widetilde{\omega}_m$. Its contribution is at most $C E_0 \widetilde{E}_m$ because $a_m \eta_m^{-1/2} = \eta_m^{1/6} \le 1$ on low modes and $a_m \eta_m^{-1} < 1$ on high modes. For $m = 0, l \ne 0$ the last two estimates in~\eqref{eq:component-bounds} and $|l| \ge \kappa$ give $C E_l \widetilde{E}_0$. The pair $l = m = 0$ contributes nothing to $R_0$.

It remains to sum the coefficients. Let $e_i, g_j$ be the block $\ell^2$ norms of $E, \widetilde{E}$ on $2^i \le |n| < 2^{i+1}$, with lower endpoint $K_i = \kappa 2^i$. If $i \le j - 3$, the modulus of $k = l + m$ is between $3 K_j / 4$ and $9 K_j / 4$, so the output lies in block $j - 1$, $j$ or $j + 1$. We take the lower block in $\ell^1$. It has at most $2^{i+1}$ indices, so Cauchy--Schwarz costs a factor of order $K_i^{1/2}$. This cancels $K_i^{-1/2}$ in~\eqref{eq:conv-weight}. The $\ell^2$ norm of the convolution is thus bounded by $C c_i e_i g_j$, with $c_i = \max(1, \sqrt{\nu}\,K_i)^{-1}$.

Here the logarithm enters. For the dual exponent $p' = p/(p-1)$ (with $p' = \infty$ at $p = 1$),
\[
  \|c\|_{\ell^{p'}} \lesssim N^{1/p'} = M_p,
\]
since at most $C_L N$ blocks have $c_i = 1$ and the tail is geometric with ratio $1/2$. H\"older's inequality in the lower block and finite overlap in the higher block give~\eqref{eq:bilinear-Dp} for $i \le j - 3$. Interchanging the roles of the two sequences in the symmetric majorant treats $j \le i - 3$.

For $|i - j| \le 2$ the two inputs may nearly cancel. Cauchy--Schwarz and~\eqref{eq:conv-weight} bound a single output coefficient by $C K_j^{-1/2} e_i g_j$. The output vanishes on blocks $h \ge j + 4$. On a block $0 \le h \le j + 3$ its $\ell^2$ norm is at most $C 2^{(h-j)/2} e_i g_j$ by counting output modes. The single mean $k = 0$ satisfies the same estimate as the lowest block since $K_j^{-1/2} = \kappa^{-1/2} 2^{-j/2}$. The geometric sum in $h$ costs $C e_i g_j$, and $\sum_{|i-j| \le 2} e_i g_j \le 5\|e\|_2\|g\|_2 \le 5\|e\|_p\|g\|_p$. Passage from finite sums by approximation proves~\eqref{eq:bilinear-Dp}.
\end{proof}

\paragraph{Summing only the low blocks absolutely.}
Write $\cD^{[\nu]}$ for~\eqref{eq:Dnu} on sequences, and let $X^{[\nu]} = \cD^{[\nu]}(E)$ and $\widetilde{X}^{[\nu]} = \cD^{[\nu]}(\widetilde{E})$. Only the lower input in a separated pair required the logarithmic factor. Keeping its weighted sum gives both estimates
\begin{equation}\label{eq:bilinear-mixed}
  \begin{aligned}
    \cD^{[\nu]}(R) &\lesssim X^{[\nu]} \widetilde{X}^{[\nu]}, \\
    \cD_2(R) &\lesssim X^{[\nu]} \widetilde{X}_2 + X_2 \widetilde{X}^{[\nu]}.
  \end{aligned}
\end{equation}
Indeed, we split at $\sqrt{\nu}\,K_i = 1$. Cauchy--Schwarz on the tail, where $\sum_{\sqrt{\nu}\,K_i > 1} c_i^2 < 4/3$, gives $\sum_{i \ge 0} c_i e_i \lesssim X^{[\nu]}$. For a separated pair ($i \le j - 3$ or $j \le i - 3$) the higher input shifts by at most one block. Such shifts are uniformly bounded on $\cD^{[\nu]}$ since at most one block crosses the cutoff and its norm is bounded by the norm on its original side. For the second estimate the higher sequence can simply be summed in squares.

The comparable pairs were already summed in $\ell^1$ over outputs at cost $C X_2 \widetilde{X}_2$, and the mean inputs multiply one sequence by a scalar. This proves both bounds. We also have
\[
  D_2(v) \le D^{[\nu]}(v) \le C_L M_p D_p(v),
\]
by H\"older on the at most $C_L N$ low blocks and $\ell^p \subset \ell^2$ on the tail.

\paragraph{The solution map and its power series.}
We include the low-mode decomposition $(A_k, B_k)$ and the mean $U$ in the space with norm $X_p$. We require $W_k$ continuous in $L^2$ with $V_k = \cK W_k$ and vanishing moments~\eqref{eq:moments}, and $U$ continuous in $H^1_0$. This space is complete. The limits in the component norms agree as distributions, so the decomposition, the moment conditions and the velocity relation~\eqref{eq:biot-savart} pass to the limit. Completeness in $\cD_p$ follows by summing the tail bounds.

For fixed $\nu > 0$, the curl identity and uniform convergence of the Fourier tails show that $X_p$ controls $C_b([0,\infty); H^1_0(\Omega))$. The products obtained by completion agree locally in $L^1$ with pointwise products, since both factors converge in $L^2_{\loc,t} L^2_{x,y}$ and $\inf_{k \ne 0} a_k > 0$ for fixed $\nu$.

Let $\cB(u,\widetilde{u})$ denote the zero-initial-data linear solution driven by the bilinear flux of Lemma~\ref{lem:products}, and let $S_\nu v$ include its linear decomposition. Combining~\eqref{eq:mean-est}, \eqref{eq:unified-linear}, and~\eqref{eq:bilinear-Dp} gives
\begin{equation}\label{eq:contraction}
  X_p(S_\nu v) \le C_0 D_p(v),
  \qquad
  X_p(\cB(u,\widetilde{u})) \le K X_p(u) X_p(\widetilde{u}),
  \qquad
  K = \frac{C_2 M_p}{\sqrt{\nu}}.
\end{equation}
With $c_0 \le (16 C_0 C_2)^{-1}$, the closed ball $\{X_p(u) \le 2 C_0 D_p(v)\}$ is invariant under $u \mapsto S_\nu v + \cB(u,u)$. The Lipschitz constant is at most $4 K C_0 D_p(v) \le 1/4$. The unique fixed point in this ball satisfies~\eqref{eq:main-bound}.

The estimates also hold over the complex numbers. Consider the series $u = \sum_{n \ge 1} P_n(v)$ defined by $P_1(v) = S_\nu v$ and $P_n(v) = \sum_{i=1}^{n-1} \cB(P_i(v), P_{n-i}(v))$. We have $\sum_{n=1}^M X_p(P_n(v)) \le 2 C_0 D_p(v)$ for every $M$. Indeed, in~\eqref{eq:contraction} the square of the preceding partial sum bounds the sum of all the products needed at the next step.

The same induction at $2v$ gives $\sum_{n\ge1}2^n X_p(P_n(v))\le 4 C_0 D_p(v)$ since $8K C_0D_p(v)\le 1/2$. Thus the series converges uniformly even on the closed ball in~\eqref{eq:smallness}. Substitution in the equation identifies its sum with the fixed point. In particular,
\[
  Q_\nu(v,w) = \tfrac{1}{2}\bigl(\cB(S_\nu v, S_\nu w) + \cB(S_\nu w, S_\nu v)\bigr),
\]
so~\eqref{eq:contraction} gives $Y(Q_\nu(v,v)) \le C' M_p/\sqrt{\nu}$ for $D_p(v)\le 1$, as required in~\eqref{eq:quad-sharp}.

For Theorem~\ref{thm:finite-blocks} we iterate in $X^{[\nu]}$. This space is complete by equivalence with $X_2$ for fixed $\nu$. The first estimate in~\eqref{eq:bilinear-mixed} gives~\eqref{eq:contraction} in $X^{[\nu]}$ with $M_p$ replaced by $1$ and with data norm $D^{[\nu]}$. The power series argument applies unchanged. Enlarging $C_0, C_2$ to cover both mixed estimates and taking $c_2 \le (16 C_0 C_2)^{-1}$ gives $X^{[\nu]} \le 2 C_0 D^{[\nu]}(v)$. The second estimate yields
\[
  X_2 \le C_0 D_2(v) + 2 C_2 \nu^{-1/2} X^{[\nu]} X_2.
\]
Since $2 C_2 \nu^{-1/2} X^{[\nu]} \le 1/4$, absorbing the second term yields $X_2 \le 2 C_0 D_2(v)$, proving the sharper $C D_2(v)$ right-hand side in Theorem~\ref{thm:finite-blocks}.

\section{Strong solutions and regularity up to the walls}\label{sec:regularity}

The fixed point controls the projected forcing in the energy space. We use this to identify the strong solution, and then obtain smoothness up to the boundary for $t > 0$. Time differences preserve the no-slip condition, so we estimate them first and recover spatial derivatives by elliptic regularity. Constants in this section may depend on $\nu$, the finite time interval and the orders of differentiation.

Let $\mathbb{P}$ be the direct sum of the modal Leray projections $\Pi$ on nonzero modes together with $(g^1, g^2) \mapsto (g^1, 0)$ on the horizontal mean, and let $\mathbb{A} = -\mathbb{P}\Delta$ be the physical Stokes operator (the direct sum of $k^2 \cA$ in unmodulated coordinates and $-\partial_y^2$ on the mean). Its form norm is $\|\nabla u\|_2$. Summing~\eqref{eq:modal-heat} across the eigenbasis shows on every finite interval $[0,T]$ that for solenoidal $u(0) \in H^1_0(\Omega)$ and projected $g \in L^2(0,T; L^2(\Omega))$,
\begin{equation}\label{eq:strong-stokes}
  u_t + \nu\mathbb{A} u = g
  \quad \Longrightarrow \quad
  u \in C([0,T]; H^1_0(\Omega)), \quad u_t, \mathbb{A} u \in L^2(0,T; L^2(\Omega)).
\end{equation}
For the fixed point, the projected shear and nonlinear terms belong to $L^2_{\loc,t} L^2$ by~\eqref{eq:bilinear-Dp} and $u \in C_b([0,\infty); H^1_0(\Omega))$. Indeed $\mathbb{P}$ removes the mean normal force, the only flux component omitted in the product estimate. Rescaling Lemma~\ref{lem:stokes}, using $|k| \ge \kappa$ and treating the mean by sine series gives $\|u\|_{H^2} \lesssim \|\mathbb{A} u\|_2$.

More generally, for every integer $m \ge 0$,
\begin{equation}\label{eq:high-stokes}
  \|\mathbb{P} f\|_{H^m} \le C_m \|f\|_{H^m},
  \qquad
  \|u\|_{H^{m+2}} \le C_m \|\mathbb{A} u\|_{H^m}.
\end{equation}
In scaled coordinates $g = \Pi f$ satisfies $(g^2)' = -i g^1$ by incompressibility and $(g^1)' = (f^1)' - i f^2 + i g^2$ because $f - g$ is a gradient. Induction from $m = 0$ gives the projection estimate. In the construction of $\cA^{-1} g$ in Lemma~\ref{lem:stokes}, $W_D = -\chi$ has $H^{m+1}$ norm bounded by $\|g\|_{H^m}$. The harmonic projection is uniformly bounded into $H^{m+1}$, so differentiating $(1 - \partial_z^2)V = (-W', iW)$ gives the elliptic estimate by induction.

These estimates rescale with the correct powers since the squared modal $H^m$ norm is comparable to $\sum_{j=0}^m |k|^{2(m-j)}\|\partial_y^j f_k\|_2^2$ for $|k| \ge \kappa$. For the mean it suffices to differentiate $-U'' = g_0^1$.

We also use the standard channel product inequalities
\begin{equation}\label{eq:channel-prod}
  \|f\|_4^2 \lesssim \|f\|_2 \|f\|_{H^1},
  \qquad
  \|f\|_\infty \lesssim \|f\|_{H^2},
  \qquad
  \|a\cdot\nabla b\|_{H^{m-1}} \le C_m \|a\|_{H^m}\|b\|_{H^m}
  \quad (m \ge 2).
\end{equation}
For the first inequality we bound $|f(x,y)|^2$ separately in $x$ and $y$ by the slice average plus $2\int |f f_x|$ and $2\int |f f_y|$, respectively. Multiplying the two bounds, integrating and applying Cauchy--Schwarz gives the claim. The second follows by iterating the one-dimensional $H^1 \hookrightarrow L^\infty$ embedding in $x$ and $y$. In the product rule for the third, we put an undifferentiated factor in $L^\infty$. When both factors are differentiated, each derivative has order at most $m - 1$, so both factors belong to $L^4$. To justify approximation up to a wall we use the reflection $\sum_{j=1}^{m+1} c_j f(y_{\wall} - j s)$, where $\sum c_j (-j)^l = 1$ for $0 \le l \le m$, followed by cutoff and mollification.

We recover the periodic pressure $p$ from the orthogonal complement of $\mathbb{P}$. On nonzero modes we use the gradient representation, and for the mean we integrate the normal component in $y$. Fixing the spatial average determines the pressure. This proves that $u$ solves~\eqref{eq:NS} in the strong sense.

For uniqueness let $z = v_1 - v_2$ be the difference of two strong solutions with the same initial data. For real solutions, testing with $z$ eliminates transport by $y$ and $v_1$. The remaining nonlinear pairing is bounded by $\|\nabla v_2\|_2 \|z\|_4^2 \le \frac{\nu}{2}\|\nabla z\|_2^2 + C_\nu \|\nabla v_2\|_2^2 \|z\|_2^2$ by zero trace and~\eqref{eq:channel-prod}. The linear coupling costs at most $\frac{1}{2}\|z\|_2^2$, so Gronwall's inequality gives $z \equiv 0$. For complex solutions the advection by $v_1$ costs at most $\|v_1\|_\infty \|\nabla z\|_2 \|z\|_2$. We can again absorb a fraction of the viscosity since $\|v_1\|_\infty \in L^2_{\loc,t}$.

To prove positive-time smoothness up to the walls, put $v_j = \partial_t^j u$, $C(a,b) = \mathbb{P}(a\cdot\nabla b)$, and $L a = \mathbb{P}(y\partial_x a + (a^2,0))$. We prove inductively for every integer $j \ge 0$ and every compact positive time interval $J \subset (0,\infty)$ that
\begin{equation}\label{eq:time-reg}
  v_j \in C(J; H^1_0(\Omega)) \cap L^2(J; H^2(\Omega)),
  \qquad (v_j)_t \in L^2(J; L^2(\Omega)).
\end{equation}
The case $j = 0$ follows from~\eqref{eq:strong-stokes}. Assume~\eqref{eq:time-reg} through order $j$. On a slightly larger compact interval of positive times let $z_h = \delta_h v_j$ be the forward difference quotient for small $h > 0$. The discrete product rule leaves two terms containing $z_h$, namely $C(z_h, u(t+h))$ and $C(u, z_h)$. All other nonlinear terms are uniformly bounded in $L^2_t L^2$. Indeed, $\delta_h v_i$ for $i < j$ is an average of $v_{i+1}$, and $\|C(a,b)\|_2 \lesssim \|a\|_{H^2}\|b\|_{H^1}$. Also $z_h$ is uniformly bounded in $L^2_t L^2$ by averaging $(v_j)_t$.

We multiply $z_h$ by a time cutoff vanishing near the left endpoint and equal to $1$ on a smaller interval containing $J$ in its interior. Write $Z$ for the product. The preceding bound controls the term from differentiating the cutoff. In the equation for $Z$ we test with $Z$. The leading nonlinear terms cost at most $C\|Z\|_2\|Z\|_{H^1}\|u(t+h)\|_{H^1}$ and $\|u\|_\infty\|Z\|_2\|\nabla Z\|_2$, and the linear term at most $C\|Z\|_2\|Z\|_{H^1}$. Young's inequality and Gronwall's inequality with the integrable coefficient $C_\nu(1 + \|u\|_\infty^2 + \|u(t+h)\|_{H^1}^2)$ give uniform $L^\infty_t L^2 \cap L^2_t H^1$ bounds.

A second cutoff, supported in the smaller interval and equal to one on $J$, allows the test against $\mathbb{A} Z$. At fixed $h$ this test follows from~\eqref{eq:time-reg} by finite eigenvector truncation. By~\eqref{eq:channel-prod} the two leading nonlinear terms are bounded in $L^2$ by $C(\|u(t+h)\|_{H^2} + \|u(t)\|_{H^2})\|Z\|_{H^1}$. Absorption and Gronwall's inequality give uniform $L^\infty_t H^1 \cap L^2_t H^2$ bounds. The equation then gives uniform $L^2_t L^2$ bounds on $Z_t$.

As $h \downarrow 0$, continuity of translations identifies $v_{j+1} = (v_j)_t$ by strong convergence in $L^2_t L^2$. Weak compactness gives the higher norms. The differentiated equation follows in distributions with the binomial product rule, and~\eqref{eq:strong-stokes}, started at almost any slightly earlier time, gives continuity in $H^1_0$. This proves~\eqref{eq:time-reg} for every $j \ge 0$.

To upgrade spatial regularity, observe that for any $\delta > 0$,
\[
  \|f\|_\infty \le \delta\|f\|_{H^2} + C_\delta\|f\|_{H^1},
\]
by the $y$-slice bound in $H^1_x$, namely $\sup_y \|f(\cdot,y)\|_{H^1_x}^2 \le C\|f\|_{H^1}^2 + C\|f\|_{H^1}\|f\|_{H^2}$, followed by the $x$-embedding and Young's inequality. Applying~\eqref{eq:high-stokes} to the equation for $v_j$ at almost every time bounds $\nu\|v_j\|_{H^2}$ by a bounded function plus $C\sum_{i=0}^j \|v_i\|_\infty \|v_{j-i}\|_{H^1}$. We sum over $0 \le j \le M$ before choosing $\delta$ sufficiently small to absorb all the second derivatives at once. Thus $v_j \in L^\infty_t H^2$ locally for every $j$.

The same interpolation, first taking $\delta$ small and then using continuity in the form norm, gives continuity of $v_j$ in $L^\infty$. The bilinear terms are therefore continuous in $L^2$, whence $v_j \in C_t H^2$ by~\eqref{eq:high-stokes}. Induction in $m \ge 2$ using~\eqref{eq:high-stokes} and~\eqref{eq:channel-prod} gives $v_j \in C(J; H^m(\Omega))$ for every $j, m \ge 0$. Sobolev embedding gives joint $C^\infty$ regularity of $u$, and the complementary projection gives it for $p$, up to both walls for $t > 0$. This proves Theorems~\ref{thm:nonlinear} and~\ref{thm:finite-blocks}.

\section{Interior transport and the quadratic lower bound}\label{sec:obstruction}

In the upper bound of Section~\ref{sec:nonlinear}, velocities from many low blocks can act on the same vorticity. To realize that sum we choose the larger packets to have the same vertical velocity near the origin. A single vortex of diameter comparable to $\sqrt{\nu}$ then detects their combined transport. We will test the mixed stress in the interior, placing both derivatives on a fixed test function so that only the velocities need to be approximated.

\subsection{A common time interval for the packets}\label{subsec:packet}

The packets must retain their initial velocities near the origin for a time independent of scale. In local coordinates $(X,Y)$ write $B_R$ for the disk of radius $R$ centered at $(0,0)$. Let $a$ be a smooth solenoidal field supported in $B_4$. At scale $0 < s \le s_0 = \min(L/40, 1/20)$ define $a_s(x,y) = a(x/s, y/s)$ by $L$-periodic extension in $x$. For $s \ge \sqrt{\nu}$ put
\[
  A(t,X,Y) = (S_\nu(t) a_s)(sX, sY),
  \qquad \alpha = \frac{\nu}{s^2} \le 1.
\]
On the enlarged channel $\T_{L/s} \times (-1/s, 1/s)$ equipped with ordinary Lebesgue measure in $(X,Y)$, the rescaled linear velocity $A$ solves $A_t + Y\partial_X A + (A^2, 0) - \alpha\Delta A + \nabla P = 0$ with no-slip walls at $Y = \pm 1/s$. We claim
\begin{equation}\label{eq:packet-linf}
  \sup_{0 < t \le 1} t^{-1/2}\|A(t) - a\|_{L^\infty(B_1)} \le C_a,
\end{equation}
with $C_a$ independent of $s$, the enlarged period $L/s$, and $\alpha \in (0,1]$.

Testing the linear equation with $A$ gives $\frac{1}{2}(\|A\|_2^2)' + \alpha\|\nabla A\|_2^2 \le \frac{1}{2}\|A\|_2^2$. Multiplying by $e^{-t}$ and integrating yields $\sup_{[0,1]}\|A\|_2^2 + \alpha\int_0^1 \|\nabla A\|_2^2\,dt \le C_a$. The difference $D(t) = A(t) - a$ starts from zero and has uniformly $L^2$-bounded forcing $\alpha\Delta a - Y\partial_X a - (a^2,0)$. Consequently $b(t) = \|D(t)\|_2$ satisfies $b' \le b/2 + C_a$. To justify division at zero we divide $\frac{1}{2}(b^2)'$ by $\sqrt{b^2 + \delta^2}$ and let $\delta \downarrow 0$. Integration gives $b(t) \le C_a' t$ on $[0,1]$.

To get interior $H^2$ control we must avoid division by $\alpha$. The curl $w = \curl_{X,Y} A$ solves $w_t + Y\partial_X w = \alpha\Delta w$ away from the walls. Localizing in the original variables would introduce a transport error without a small coefficient. In sheared coordinates $q(t,Z,Y) = w(t, Z + tY, Y)$ the equation becomes
\[
  q_t = \alpha\bigl[\partial_Z^2 + (\partial_Y - t\partial_Z)^2\bigr] q.
\]
The diffusion matrix (after factoring out $\alpha$) has determinant $1$ and trace $2 + t^2 \le 3$ on $[0,1]$, hence eigenvalues in $[1/3, 3]$. Because spatial differentiation commutes with this sheared diffusion operator, for every derivative order $m \in \{0,1,2\}$ and nested radii $1 < r < R \le 8$,
\begin{equation}\label{eq:sheared-reg}
  \begin{split}
    &\sup_{[0,1]} \sum_{|\beta|=m} \|\partial^\beta q\|_{L^2(B_r)}^2
      + \alpha \int_0^1 \sum_{|\beta|=m} \|\nabla\partial^\beta q\|_{L^2(B_r)}^2\,dt \\
    &\qquad \le C_{a,m,r,R}\left(1 + \alpha \int_0^1 \sum_{|\beta|=m}
      \|\partial^\beta q\|_{L^2(B_R)}^2\,dt\right).
  \end{split}
\end{equation}
We test against $\chi^2 \partial^\beta q$ with a smooth cutoff $\chi = 1$ on $B_r$ supported in $B_R$. Cauchy--Schwarz in the diffusion form absorbs the cross term into half that form. Integration over $[0,1]$ gives~\eqref{eq:sheared-reg}, since the data are smooth and the cutoff error still carries the viscosity.

To justify the test from $t = 0$ we convolve in $(Z,Y)$ on a scale smaller than the distance from the support of $\chi$ to $\partial B_R$. The unit-mass mollifier preserves the outer $L^2(B_R)$ bound on the support of the test. Weak compactness and continuity of the velocity in $H^1_0$ justify the limit and the initial term.

We use~\eqref{eq:sheared-reg} on successive pairs of radii from $R = 8, 7, 6, 5$, for $m = 0, 1, 2$ in turn. The energy bound $\alpha\int_0^1 \|w\|_2^2\,dt \le C_a$ starts the iteration at $m = 0$ since $(Z,Y) \mapsto (Z+tY,Y)$ has Jacobian $1$. At each step the time integral on the left supplies the next right-hand side, with the same viscosity factor. The chart stays inside the channel since $|X| \le |Z| + |Y| \le 16 < L/(2s_0)$ and $|Y| \le 8 < 1/s_0$. Thus $w$ is uniformly bounded in $H^2(B_2)$, as the inverse shear takes $B_2$ into $B_5$ throughout $[0,1]$.

We now recover derivatives of the velocity. Applying $\|\nabla(\chi A)\|_2^2 = \|\curl(\chi A)\|_2^2 + \|\divg(\chi A)\|_2^2$ with a cutoff for $B_{7/4} \subset B_2$ and repeating the estimate on first derivatives for $B_{3/2} \subset B_{7/4}$ bounds $A$ in $H^2(B_{3/2})$ uniformly. For compactly supported $f \in H^2(\R^2)$, splitting the Fourier $L^1$ norm at radius $R$ gives $\|f\|_\infty \lesssim R\|f\|_2 + R^{-1}\|\Delta f\|_2$. Optimization gives $\|f\|_\infty \lesssim \|f\|_2^{1/2}\|\Delta f\|_2^{1/2}$. We apply this to $A - a$ multiplied by a cutoff equal to $1$ on $B_1$ and supported in $B_{3/2}$. The bound $\|A(t) - a\|_2 \le C_a' t$ gives~\eqref{eq:packet-linf}.

\subsection{The mixed stress and proof of Theorem~\ref{thm:sharpness}}\label{subsec:quad-proof}

The larger packets will be constant on the support of the smaller one at the initial time. Write $\nabla^\perp = (\partial_Y, -\partial_X)$. For a smooth radial cutoff $\theta$ equal to $1$ on $B_2$ and supported in $B_3$, the field $a = \nabla^\perp(-X\theta)$ satisfies $a = e_2$ on $B_2$. For the smaller packet let $\varphi$ be a nonzero smooth real bump supported in $B_{1/2}$. We take $b = \nabla^\perp \varphi$ and use as our test function
\[
  g = \partial_Y \curl b = \partial_Y \Delta \varphi.
\]
We have $g \not\equiv 0$. Otherwise $\Delta\varphi$ would be independent of $Y$ and compactly supported, hence zero, forcing $\nabla\varphi \equiv 0$. The cutoffs can be constructed from $e^{-1/t}\1_{t > 0}$.

Put $h = \sqrt{\nu}$ and $s_j = s_0 2^{-j}$ for $0 \le j < J$, retaining precisely the scales $s_j \ge 4h$, so for $\nu$ sufficiently small,
\[
  J = 1 + \lfloor \log_2(s_0 / (4h)) \rfloor \asymp_L 1 + \log(1/\nu).
\]
Form the two smooth clamped solenoidal data
\begin{equation}\label{eq:obstruction-data}
  v = J^{-1/p} \sum_{j=0}^{J-1} a_{s_j},
  \qquad
  w = b_h.
\end{equation}
We verify that $D_p(v) + D_p(w) \le C_L$ uniformly in $p \in [1,2]$ and small $\nu$. For any compactly supported smooth profile $c$, the curl of $c_s$ is $s^{-1}(\curl c)(x/s, y/s)$. Changing variables in $x$, integrating by parts twice when $|k|s \ge 1$, and changing variables in $y$ bounds each horizontal Fourier mode by
\[
  \|(\curl c_s)_k\|_{L^2_y} \le C_L s^{1/2}(1 + |k|s)^{-2}.
\]
The $i$-th block of $c_s$ has norm at most $C_L (2^i s)^{1/2}(1 + 2^i s)^{-2}$. For $s = s_j$ this is bounded by $C_L 2^{-|i-j|/2}$. Convolution of this summable sequence with the $\ell^p$ vector $(J^{-1/p})_{0 \le j < J}$ of $\ell^p$ norm $1$ bounds the nonzero blocks of $v$ uniformly. For the mean it suffices to sum $s_j^{1/2}$. The single scale $s = h$ has the same uniform $D_p$ bound by splitting at $2^i h = 1$.

We observe both evolutions at the smaller scale. Put $A_h(t,X,Y) = (S_\nu(t) v)(hX, hY)$, $B_h(t,X,Y) = (S_\nu(t) w)(hX, hY)$ and $m = J^{1-1/p}$. Since $h/s_j \le 1/4$ and $a = e_2$ on $B_2$, the common time estimate~\eqref{eq:packet-linf} gives on $B_1$ for $0 < t \le 1$
\[
  |A_h(t,X,Y) - m e_2| \le C m \sqrt{t},
  \qquad
  |B_h(t,X,Y) - b(X,Y)| \le C \sqrt{t}.
\]
Define the rescaled quadratic response
\[
  Z(t,X,Y) = h\,Q_\nu(v,w)(t, hX, hY),
  \qquad
  W = \curl_{X,Y} Z = h^2 (\curl Q_\nu(v,w))(t, hX, hY).
\]
The mixed coefficient in~\eqref{eq:NS} has the factor one half from symmetrization. After rescaling by $h = \sqrt{\nu}$, the factor $h$ in $Z$ cancels the $1/h$ from convection. Taking the curl gives
\begin{equation}\label{eq:mixed-stress}
  (\partial_t + Y\partial_X - \Delta) W
  = -\tfrac{1}{2}\curl\divg(A_h \otimes B_h + B_h \otimes A_h),
\end{equation}
where $\divg$ acts on the second index. We pair the right-hand side with $g \in C^\infty_c(B_{1/2})$ and move both derivatives to $g$. Replacing $A_h, B_h$ by $m e_2, b$ now costs at most $C m\sqrt{t}\,\|\nabla^2 g\|_{L^1}$. The identity $\divg(e_2 \otimes b + b \otimes e_2) = \partial_Y b$ gives the leading pairing $-\frac{m}{2}\langle \curl(\partial_Y b), g \rangle = -\frac{m}{2}\|g\|_2^2$. Thus we can fix $\tau \in (0,1)$ independently of $\nu$ and $p$ so that this pairing with the full right-hand side is at most $-\frac{m}{4}\|g\|_2^2$ on $(0,\tau)$.

We test~\eqref{eq:mixed-stress} against $\zeta(t) g(X,Y)$ with $\zeta \in C^\infty_c(0,\tau)$ nonnegative and $\int_0^\tau \zeta(t)\,dt = 1$. The adjoint $(-\partial_t - Y\partial_X - \Delta)$ applied to $\zeta g$ has a fixed $L^1_t L^2_{X,Y}$ norm independent of $\nu$ and $p$. The sign just proved therefore implies $\sup_{0 < t < \tau}\|W(t)\|_{L^2(B_1)} \ge c m$. Under $(x,y) = (hX, hY)$ the $L^2$ norm of $W$ is multiplied by $1/(h\sqrt L)$ to recover the physical curl norm. Hence
\[
  \sup_{0 < t < \tau}\|\curl Q_\nu(v,w)(t)\|_{L^2(\{x^2+y^2 < \nu\})}
  \ge \frac{c_L m}{h} \asymp_L \frac{M_p}{\sqrt{\nu}}.
\]
Since $d(y) = 1 - |y| \ge 1/2$ on $x^2 + y^2 < \nu$ the lower bound persists in $\cY_{\loc}$. To pass to a single real datum we use
\[
  4 Q_\nu(v,w) = Q_\nu(v+w, v+w) - Q_\nu(v-w, v-w)
\]
and the triangle inequality. At least one choice of $v \pm w$ has a diagonal response at least twice the mixed lower bound. Dividing that datum by its uniformly bounded $D_p$ norm proves Theorem~\ref{thm:sharpness}. \qed

\subsection{Linear approximation and proof of Theorem~\ref{thm:real-obstruction}}\label{subsec:real-obs-proof}

The coefficient bound first gives a restriction on any bounded analytic continuation of the solution map. We then compare the quadratic term with the whole tail of the series for real amplitudes.

\begin{corollary}[Analytic continuation and quadratic remainder radius]\label{cor:analytic-reach}
Suppose a positive family of radii $R_\nu$ has the property that, for some viscosity-independent constant $C$ and every real smooth solenoidal clamped $v$ with $D_p(v) \le 1$, the amplitude germ $z \mapsto \cU_\nu(zv)$ extends analytically to $\{|z| < R_\nu\}$ in the norm $\cY$ with bound $C R_\nu$. Then $R_\nu \le C_L' C\sqrt{\nu}/M_p$. Conversely, $R_\nu = c_0\sqrt{\nu}/M_p$ enjoys this property. The same necessary upper bound holds if $\cY(\cU_\nu(av) - a S_\nu v) \le C |a|^2/R_\nu$ for all sufficiently small real $a$.
\end{corollary}

\begin{proof}
The average of $\rho^{-2} e^{-2i\theta} \cU_\nu(\rho e^{i\theta} v)$ over $\theta \in [0,2\pi]$ extracts $Q_\nu(v,v)$ for small $\rho$. It is independent of $\rho \in (0, R_\nu)$ by $\partial_\theta = i\rho\partial_\rho$ and integration by parts. Thus $\cY(Q_\nu(v,v)) \le C R_\nu/\rho^2$. Letting $\rho \uparrow R_\nu$ and applying~\eqref{eq:quad-sharp} proves necessity. Sufficiency follows from the series bound obtained from~\eqref{eq:contraction}.

Under the real remainder hypothesis we divide by $a^2$ and let $a \to 0$ at fixed $\nu$. Convergence of the power series gives the same bound on the quadratic coefficient.
\end{proof}

For $p = 2$ this excludes a quadratic fixed-point proof on the full $c\sqrt{\nu}$ ball in physical $H^1_0$ whenever the linear map from $D_2$ and the observation into $\cY$ are uniformly bounded and the bilinear map has norm $O(\nu^{-1/2})$. Such bounds would give the excluded estimate on the second coefficient by composition. For real solutions we can see the obstruction directly.

\begin{proof}[Proof of Theorem~\ref{thm:real-obstruction}]
For each $(\nu,p)$ let $v_\nu$ with $D_p(v_\nu) \le 1$ be the real smooth datum obtained by polarization. We have $\cY_{\loc}(Q_\nu(v_\nu, v_\nu)) \ge c_A / r_{\nu,p}$. This datum will be kept fixed as the amplitude varies.

Write $P_n(v)$ for the degree-$n$ term in Section~\ref{sec:nonlinear}. At $\rho = c_0 r_{\nu,p}$ we proved $\sum_{n \ge 1} \rho^n X_p(P_n(v)) \le 2 C_0 \rho$ uniformly for $D_p(v) \le 1$. If $C_E$ is the embedding constant from $X_p$ into $Y$, we may factor $(|a|/\rho)^j$ out of the tail starting at degree $j$. Thus for $|a| \le \rho$,
\[
  Y\!\left(\sum_{n \ge j} a^n P_n(v)\right)
  \le 2 C_E C_0 \rho \left(\frac{|a|}{\rho}\right)^j.
\]
The choice $j = 2$ proves the upper bound in~\eqref{eq:real-obs}. With $j = 3$ the entire remainder after the quadratic term is bounded by $c_A |a|^2 / (2 r_{\nu,p})$ provided
\[
  |a| \le c_* r_{\nu,p},
  \qquad
  c_* = \min\left(\frac{c_0}{2},\, \frac{c_A c_0^2}{4 C_E C_0}\right).
\]
The same bound applies to the local observation, which is dominated by the full norm. Subtracting it from the quadratic lower bound gives~\eqref{eq:real-obs} for both signs of $a$ throughout the stated interval.

If $R_\nu \le B r_{\nu,p}$ then $s_0' = c_*/B$ and $\beta(s) = C B s$ give the required modulus by~\eqref{eq:real-obs}. Conversely, if the ratios are unbounded as viscosity tends to zero, we have $R_\nu / r_{\nu,p} \to \infty$ along a sequence $\nu\downarrow0$. Taking $a = c_* r_{\nu,p}$ and $s = a/R_\nu \to 0$ in the definition of the modulus forces $\beta(s) \ge c c_* > 0$ by~\eqref{eq:real-obs}, a contradiction.
\end{proof}

\section{Sharp vorticity amplification at a no-slip wall}\label{sec:wall-sharp}

We return to the single mode in the introduction. The loss of one moment under free transport forces a definite mass of the corrector near the left wall. To obtain sharpness of the factor $\nu^{1/4}$ in~\eqref{eq:main-bound} we must locate this mass in a strip separated both from the wall and from the interior.

\begin{proof}[Proof of Theorem~\ref{thm:wall}]
For the upper bound we interpolate by H\"older between $\alpha = 0$ and $\alpha = 1/2$ in Proposition~\ref{prop:low-modes}, using $d = D/k$ and the unweighted estimate for $A$.

For the lower bound we use $(z, H, \eta, \mu)$ from~\eqref{eq:rescaling} with $k > 0$ fixed. We need $f \in C^\infty_c(0,H)$ with $\|f\|_2 = 1$, satisfying $\int_0^H h_j f\,dz = 0$ for $j \in \{l,r\}$ but also $\int_0^H h_l e^{-iz} f\,dz \ne 0$.

The weight $h_l e^{-iz}$ lies outside $\operatorname{span}\{h_l, h_r\}$. Indeed, evaluation at $z = H$ would force the coefficient of $h_r$ to vanish, and $e^{-iz}$ is nonconstant. If the third functional vanished on the common kernel of the first two, it would factor through their map to $\mathbb C^2$. It would then be a linear combination of them, contradicting the independence of the weights as distributions. Since the first two weights are real, we can take a real or imaginary part with nonzero third moment and normalize it.

Let $A$ be the full-line homogeneous evolution~\eqref{eq:kelvin-kernel} of $f$ and let $B = W - A$ be the wall corrector. As $\eta \to 0$, $A(t)$ converges in $L^2(0,H)$ to the inviscid shear $e^{-itz} f$ uniformly on $t \in [0,2]$ (in Fourier space, the Gaussian multiplier tends to $1$ uniformly on bounded shifted frequencies while high-frequency tails are uniformly controlled by $\widehat{f}$). Since $\int_0^H h_l (A + B)\,dz = 0$ for all $t \ge 0$, there exist $c_f > 0$ and a closed interval $[t_1,t_2] \subset (0,2)$ containing $t = 1$ on which
\begin{equation}\label{eq:moment-lower}
  \left|\int_0^H h_l(z) B(t,z)\,dz\right| \ge c_f > 0
  \qquad (t \in [t_1, t_2])
\end{equation}
for all sufficiently small $\nu$.

To locate the mass we use Lemma~\ref{lem:wall-op} with $r = 0$. By~\eqref{eq:wall-profiles}, \eqref{eq:wall-op-vort} and Lemma~\ref{lem:rough-initial}, the $L^1_z$ mass of the inverted $j$-th profile outside $z_j \le R\eta$ for $R \ge 1$ is bounded by
\[
  C \int_{\R} |m_j(\xi)|\,e^{-c R\sqrt{\mu + |\xi_j|}}\,d\xi
  \lesssim \left(\int_{\R} (1 + |s|)^{-3/2} e^{-2c R\sqrt{|s|}}\,ds\right)^{1/2}
  \lesssim \frac{1}{R},
\]
by the substitution $u = R\sqrt{|s|}$. Each profile has bounded total $L^1_z$ mass by Cauchy--Schwarz. Since $h_l(H) = 0$ and $h_l'$ is bounded, the right strip $H - z \le R\eta$ contributes at most $O_k(R\eta)$ to~\eqref{eq:moment-lower}.

At the left wall we can also discard $z \le r_* \eta$. Indeed, $\|B\|_{L^\infty_t L^2_z} \lesssim \eta^{-1/2}$ from~\eqref{eq:wall-op-vort} and Cauchy--Schwarz bound the $L^1$ mass of $B$ there by $C\sqrt{r_*}$. We first choose $R$ large for the tails, then $r_* > 0$ small for the innermost strip. Finally, taking $\nu$ small separates the strips and makes the total discarded contribution smaller than $c_f/2$. Thus
\[
  \int_{r_* \eta}^{R \eta} |B(t,z)|\,dz \ge \frac{c_f}{2}
  \qquad (t \in [t_1, t_2]).
\]
The $L^1$ mass of the interior part $A$ on the same strip is $O(\sqrt{R\eta})\|A\|_2 = O(\sqrt{R\eta})$, negligible for small $\nu$. Applying Cauchy--Schwarz on $[r_* \eta, R\eta]$ forces $\|W(t)\|_{L^2([r_*\eta, R\eta])} \ge c' \eta^{-1/2}$, and multiplying by $d^\alpha = (z/k)^\alpha \asymp_k \nu^{\alpha/2}$ on $[r_*\eta, R\eta]$ yields the lower bound of Theorem~\ref{thm:wall}. Integrating the squared norm over $[t_1,t_2]$ confirms optimality of the $\nu^{1/4}$ spacetime factor in~\eqref{eq:main-bound}, and adding the conjugate mode produces real velocity fields without changing any power of $\nu$.
\end{proof}

A viscosity-uniform unweighted $L^2$ bound on the curl proportional to the initial curl, even on arbitrarily small real balls, would give the excluded linear bound by differentiation at zero. In this example the initial curl has compact support in the open interval. Since the stream is clamped and solves the homogeneous equation near the walls, both $\phi$ and $\phi'$ vanish there at $t = 0$.

\section{Orr growth up to the enhanced-dissipation time}\label{sec:orr-sharp}

The velocity may grow while the curl stays bounded in the interior. To measure this growth relative to the initial velocity we transfer one derivative from the initial curl to the evolving kernel. This produces a factor of time and a boundary trace. Both terms can be controlled up to $\mu^{-1} = (\nu k^2)^{-1/3}$, and a suitably phased packet attains the resulting bound.

\subsection{Fractional temporal trace estimates}\label{subsec:frac-time}

The wall estimate for velocity requires only a quarter of a time derivative. At this exponent a jump at the initial time is harmless. Write $E(t)g$ for the full-line evolution~\eqref{eq:kelvin-kernel} of $g \in L^2(0,H)$ extended by zero to $\R$. We extend time functions by zero for $t < 0$. Fix $r = \epsilon' \mu$ with $0 < 2\epsilon' \le \epsilon$ as allowed by Lemma~\ref{lem:transmission}. For $z_0 = z_j^0 \in \{0, H\}$ and $a \in \{h_j, h_j'\}$ let
\[
  I_a(t) = e^{rt + it z_0} \int_0^H a(z)\,(E(t)g)(z)\,dz,
  \qquad
  J(t) = e^{rt + it z_0} (E(t)g)(z_0).
\]
Equip functions on $\R$ with $\|q\|_{H^{1/4}}^2 = \int_{\R} (1 + |\xi|)^{1/2} |\widehat{q}(\xi)|^2\,d\xi/(2\pi)$, and for every $T \ge 1$ let $\chi_T(t) = \chi(t/T)$, where $\chi \in C^\infty_c(-2,2)$ satisfies $0 \le \chi \le 1$ and $\chi \equiv 1$ on $[-1,1]$. We claim
\begin{equation}\label{eq:H14-traces}
  \|I_a\|_{H^{1/4}} \lesssim \|g\|_2,
  \qquad
  \|\chi_T J\|_{H^{1/4}} \lesssim \eta^{-1/2}(1 + T^{1/4})\|g\|_2,
  \qquad
  \|J\|_{H^{1/4}} \lesssim \eta^{-1/2}(1 + \mu^{-1/4})\|g\|_2.
\end{equation}

For the first estimate, $h_j'$ also solves $a'' = a$, has the exponential decay of $h_j$ and satisfies the hypotheses of~\eqref{eq:weight-L2} for $(z - z_0)a$. In the absence of compatibility for $g$, the derivative of $I_a$ contains $I_a(0+)\delta_0$. We cancel this atom by subtracting $I_a(0+)\1_{t \ge 0} e^{-t}$. This function has transform $I_a(0+)/(1+i\xi)$ and hence $H^{1/4}$ norm bounded by $C\|g\|_2$. Its positive-time derivative belongs to $L^2$. The remainder therefore satisfies the $H^{3/4}$ estimate by the proof of Lemma~\ref{lem:rough-initial}. The argument also permits $2r$ in place of $r$.

For the second and third estimates, differentiating~\eqref{eq:kelvin-kernel} yields
\[
  |J(t)| + t|J'(t)| \lesssim e^{-c(\mu t)^3} T_{\eta\sqrt{t}} g,
\]
since the modulated phase derivative contributes $|s - z_0|/2$. The Gaussian absorbs this distance at the cost of $t\eta\sqrt{t} = (\mu t)^{3/2}$ when we include the time factor. The logarithmic derivative of the Gaussian times $t$ contributes $O(1 + |s-z_0|^2/(4\eta^2 t))$. We absorb the remaining terms $rt, \eta^2 t, \eta^2 t^3$ by decreasing $c$ and widening the Gaussian as in~\eqref{eq:trace-schur}.

The same bound holds for $\chi_T J$ with support restricted to $t \le 2T$, since multiplication by time offsets the scale factor in the derivative of the cutoff. Using $T_a g \lesssim a^{-1/2}\|g\|_2$, we integrate $t^{-1/2}$ over $(0, 2T)$ or against $e^{-2c(\mu t)^3}$ on $(0,\infty)$. This gives the $L^2_t$ bounds in~\eqref{eq:H14-traces}.

For the fractional seminorm, Plancherel in $t$ gives the Slobodeckij identity
\[
  \iint_{\R^2} \frac{|q(t) - q(s)|^2}{|t-s|^{3/2}}\,dt\,ds
  = C \int_{\R} |\xi|^{1/2} |\widehat{q}(\xi)|^2\,d\xi.
\]
Suppose $q$ is locally absolutely continuous on $(0,\infty)$ and vanishes on $(-\infty,0)$. For pairs of opposite signs, integration in the negative variable gives the first term below. For positive pairs with ratio at least $2$, bounding the difference by the two absolute values gives the same term. On the remaining region $t < s < 2t$ we use $|q(t) - q(s)|^2 \le (s-t)\int_t^s |q'(u)|^2\,du$. For fixed intermediate point, the integral of $(s-t)^{-1/2}$ over $u/2 < t < u < s < 2t$ costs $O(u^{3/2})$. By symmetry,
\[
  \iint_{\R^2} \frac{|q(t) - q(s)|^2}{|t-s|^{3/2}}\,dt\,ds
  \lesssim \int_0^\infty \bigl(t^{-1/2}|q(t)|^2 + t^{3/2}|q'(t)|^2\bigr)\,dt.
\]
Substituting our pointwise bound for $J$ or $\chi_T J$ yields the squared seminorm bound
\[
  C \int_0^\infty t^{-1/2} |T_{\eta\sqrt{t}} g|^2\,dt
  \lesssim \eta^{-1}\|g\|_2^2
\]
by~\eqref{eq:trace-schur} and $t = (a/\eta)^2$. This proves~\eqref{eq:H14-traces}.

We will also use a consequence of the same difference formula. Multiplication on $H^{1/4}(\R)$ by $m$ with $\|m\|_\infty + \|m\|_{\mathrm{Lip}} \le B$ has norm at most $C B$, since $|m(t) - m(s)|^2 \le C B^2 \min(1, |t-s|^2)$ is integrable against $|t-s|^{-3/2}$ in the difference variable.

\subsection{Velocity upper bound}\label{subsec:orr-upper}

We apply the trace bounds to the two components of the velocity separately. In the coordinates of~\eqref{eq:rescaling} the extension of $V_0 \in H^1_0(0,H)^2$ by zero to $\R$ introduces no boundary measure in $\curl V_0 = \partial_z V_0^1 - i V_0^2$. With $A_j = E(t) V_0^j$ for $j = 1,2$ the full-line curl evolution is
\[
  A = \partial_z A_1 + it A_1 - i A_2,
\]
since the shear translates the frequency in the derivative multiplier to $\zeta + t$. By~\eqref{eq:biot-savart} and~\eqref{eq:kelvin-kernel},
\[
  e^{rt}\|\cK A(t)\|_2
  \lesssim (1 + t) e^{-c(\mu t)^3}\|V_0\|_2
  \lesssim \bigl(1 + \min(t,\mu^{-1})\bigr)\|V_0\|_2,
\]
splitting at $t = \mu^{-1}$. Integrating by parts expresses the two moments of $A$ as
\[
  \int_0^H h_j A\,dz
  = \bigl[h_j A_1\bigr]_0^H - \int_0^H h_j' A_1\,dz
    + it \int_0^H h_j A_1\,dz - i\int_0^H h_j A_2\,dz,
\]
where only the endpoint trace at $z_j^0$ survives.

For an observation at $T \ge 1$, causality in Lemma~\ref{lem:wall-op} allows us to multiply the two moment inputs by $\chi_T$. When $1 \le T \le \mu^{-1}$, we use~\eqref{eq:wall-op-vel}, \eqref{eq:H14-traces} and the $H^{1/4}$ multiplier estimate for $t\chi_T$. The weighted wall velocity is bounded by
\[
  C\bigl(\sqrt{\eta}(1 + T) + 1 + T^{1/4}\bigr)\|V_0\|_2
  \le C'(1 + T)\|V_0\|_2.
\]
For $T \ge \mu^{-1}$ we keep the full inputs. The term $it \int_0^H h_j A_1\,dz$ is controlled by~\eqref{eq:H14-traces} at weight $2r$ and the $H^{1/4}$ multiplier $t e^{-rt}\1_{t \ge 0}$. Its supremum and Lipschitz norms are $O(\mu^{-1})$. This gives the bound $C(\sqrt{\eta}(1 + \mu^{-1}) + 1 + \mu^{-1/4})\|V_0\|_2 \le C'(1 + \mu^{-1})\|V_0\|_2$.

On $0 \le T < 1$ the real part of the unforced velocity energy identity bounds growth by $e^{T/2}$. Restoring the common velocity scaling proves~\eqref{eq:orr-upper}. For $\eta \ge 1$ the energy inequality gives decay at rate $\eta^2 - 1/2 \ge \eta^2/2$, also for complex modes.

\subsection{Compatible Orr packets}\label{subsec:orr-lower}

To attain the growth bound we choose the initial phase so that shear cancels it at the time of observation. The resulting oscillations make the two initial moment errors small.

Fix $k > 0$, so $H = 2k$, and a smooth profile $\phi \in C^\infty_c(0,H)$ with $\|\phi\|_2 = 1$. For $T \ge 1$ set $f_T(z) = e^{iTz}\phi(z)$ and correct both moments using the fixed bumps of Section~\ref{sec:prelim}. Integration by parts $m$ times in the moment integrals bounds the correction coefficients by $O_{m,k}(T^{-m})$ for each integer $m \ge 1$. For the corrected curl $f$ we have $\|f\|_2 \asymp_k 1$ for large $T$, whereas
\[
  \|\cK f\|_2 \asymp_k T^{-1}.
\]
For the upper bound we integrate once by parts in~\eqref{eq:biot-savart} and add the correction error. For the lower bound we test against $e^{iTz}\phi$. Its $H^1$ norm is at most $C(1+T)$ and its pairing with $f$ is $1 + O_k(T^{-2})$.

It remains to check how much diffusion acts before the oscillations cancel. The relevant polynomial is
\begin{equation}\label{eq:kelvin-poly}
  P_T(\zeta) = T + \int_0^T (\zeta + s)^2\,ds
  = T + \frac{T^3}{3} + T^2\zeta + T\zeta^2.
\end{equation}
Notice that both $P_T(\zeta) \ge 0$ and $P_T(0) = T + T^3/3 \ge 0$, and for every $1 \le T \le \mu^{-1}$ (recalling $\eta^2 = \mu^3$),
\[
  \eta^2\bigl|P_T(\zeta) - P_T(0)\bigr|
  = \eta^2\bigl|T^2\zeta + T\zeta^2\bigr|
  \le \mu|\zeta| + \mu^2 \zeta^2.
\]
In Fourier variables the full-line evolution of $f_T$ at time $T$ is $e^{-\eta^2 P_T(\zeta)}\widehat{\phi}(\zeta)$. Since $x \mapsto e^{-x}$ is $1$-Lipschitz on $[0,\infty)$, the evolution of $f$ at time $T$ differs in $L^2$ from $e^{-\eta^2(T + T^3/3)}\phi$ by at most $C_\phi \mu + C_{m,k} T^{-m}$. The scalar factor satisfies $e^{-\eta^2(T + T^3/3)} \ge e^{-4/3}$ for $1 \le T \le \mu^{-1}$. The wall contribution satisfies $\|\cK B(T)\|_2 \le C\sqrt{\eta}$ by~\eqref{eq:wall-op-vel} and Lemma~\ref{lem:rough-initial}.

Since $\|\cK\phi\|_2 > 0$ we first choose $T_0(k)$ large enough to control $C_{m,k}T^{-m}$ for every $T\ge T_0(k)$. We then take $\nu$ small independently of $T$. This gives $\|(S_\nu(T)v)_k\|_2 \ge c_k > 0$ uniformly up to $T = \mu^{-1}$. At $T = \mu^{-1}$ this lower bound rules out an estimate $C e^{-\lambda_\nu T}\|\omega_k(0)\|_2$ with $\lambda_\nu/\mu \to \infty$, proving Theorem~\ref{thm:orr}. \qed

\section{Scope of the bounds and the finite calculation}\label{sec:scope}

For data measured in the physical enstrophy norm, the scale $\sqrt{\nu/(1+\log(1/\nu))}$ is already forced by the error of linear approximation inside a small disk about the center of the channel. The two linear examples concern different quantities. One gives $\nu^{-1/4}$ amplification of vorticity in a wall layer of thickness comparable to $\sqrt{\nu}$. The other gives growth of velocity up to time $\mu^{-1}$.

An error of the same order as the initial perturbation is consistent with subsequent decay. Thus the lower bounds leave open stability on the full $H^1_0$ ball of radius $c_L\sqrt{\nu}$. Removing the factor $\sqrt{1+\log(1/\nu)}$ for general $H^1_0$ data would require control of the solution beyond the range of uniform linear approximation.

\paragraph{The finite sign test.}
Only the sign on the compact segment $[-16,16]$ in Lemma~\ref{lem:transmission} requires a finite calculation. The script \texttt{verify.py} recomputes $5{,}120$ backward Taylor steps of degree $140$ on the grid $10^{-150}$. It checks the size bound at $5{,}121$ nodes and the angle and modulus bounds at the $4{,}097$ nodes of the segment. The uniform error estimates in the proof extend those comparisons to the $4{,}096$ intervening cells.

The remaining checks concern rational constants, scaling exponents, the algebra of the Kelvin action~\eqref{eq:kelvin-poly} and polynomial identities for the stream function, shear and mixed stress. The tests of signed mode interactions use $l,m\in\{-48,\ldots,48\}$ and cutoffs $C\in\{1,7,16,32\}$. Separate tests use seven mixed block cutoffs. The uniform estimates beyond these special cases and the passage to infinite sums follow from the analytic arguments above.

\section*{Author Contributions and Use of AI}

Peiwei Wu and Qian Peng conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI tools (Antigravity and Codex) assisted with proof exploration, verification scripting, and manuscript preparation.

\end{document}